\documentclass[a4paper,envcountsame,envcountsect]{llncs}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,tabularx,array}
\usepackage[unicode,hidelinks]{hyperref}

\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\sign}{sign}
\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\negl}{negl}
\newcommand{\F}{\mathbb{F}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Adv}{\operatorname{Adv}}
\newcommand{\Expand}{\operatorname{Expand}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\pk}{\mathsf{pk}}
\newcommand{\Kmat}{\mathbf{K}}

\hypersetup{
  pdftitle={Direct Collapsing Reductions for Sparse-Input Linear Hashes},
  pdfauthor={Mingyi Chen},
  pdflang={en}
}

\DeclareMathVersion{disclosure}
\SetSymbolFont{operators}{disclosure}{OT1}{lmr}{m}{n}
\SetSymbolFont{letters}{disclosure}{OML}{lmm}{m}{it}
\SetSymbolFont{symbols}{disclosure}{OMS}{lmsy}{m}{n}
\SetSymbolFont{largesymbols}{disclosure}{OMX}{lmex}{m}{n}

\makeatletter
\renewcommand{\@maketitle}{%
  \vspace*{\dimexpr-18pt-69bp\relax}%
  \begingroup
    \centering
    {\Large\bfseries\boldmath\pretolerance=10000 \@title\par}
    \vspace{4.802pt}
    \fontfamily{lmr}\selectfont
    {\fontsize{11}{13}\fontseries{bx}\selectfont \@author\par}
    \vspace{2pt}
    {\fontsize{9.5}{11.6}\selectfont\institutename}
  \endgroup
  \vspace{-12.468pt}%
}
\makeatother

\begin{document}
\pagestyle{plain}

\title{Direct Collapsing Reductions for Sparse-Input Linear Hashes}
\author{Mingyi Chen}
\institute{Tsinghua University\\
  \href{mailto:chenming22@mails.tsinghua.edu.cn}{%
    \fontfamily{lmtt}\fontsize{9}{11.6}\selectfont chenming22@mails.tsinghua.edu.cn}}
\maketitle
\thispagestyle{plain}
\enlargethispage{22pt}

\begin{abstract}
\setlength{\parskip}{-0.206pt}
A sparse-input linear hash $h_M(z)=M\Expand(z)$ maps a logical input $z$ to the binary sum of at most $W$ columns of a public matrix $M$ selected by a public injective encoding $\Expand$. We study whether this unmodified function is \emph{standard collapsing} against quantum polynomial-time adversaries, directly addressing the learning parity with noise (LPN) instance of Zhandry's (CRYPTO 2022) open question on whether the underlying linear hashes are collapsing without an external compiler.

For a uniform matrix $M$, we give a direct reduction from standard collapsing to quantum decisional LPN at noise rate $\tau$ via phase averaging and a coherent \emph{signed recovery} instrument, with advantage loss $C_g=(2/(1-2\tau)^2-1)^W$; this loss is polynomial for a compressing one-hot family with $W=\Theta(n/\log n)$ and $\tau=\Theta(\log^2 n/n)$. Via semidefinite programming, we determine the exact optimal budget $C_\star=\Gamma_d^W-\beta_d^W$ of universal single-shot recovery on the complete one-hot domain, and use Dhar and Dvir's $\ell_\infty$ linear-hashing theorem to prove a \emph{simultaneous} lower bound $C_y\ge(1-\zeta-\negl(n))\Gamma_d^W$ across \emph{every} output fiber of the same uniform key. For dense--sparse LPN ($B=HS$), the same reduction preserves the hidden-factor law with an \emph{additive} compatibility error $\delta_H$ outside the recovery budget, achieving constant $e(1+o(1))$ and near-lossless $1+N^{-\chi}+o(N^{-\chi})$ loss. For public LDPC keys, we prove a constant-rate LPN barrier, exhibit weak-key collisions in bare regular ensembles, and give two restricted extractors. We construct a single-digest generator and verifier without hardness assumptions. Under short-kernel hardness, we prove the quantum-certificate equivalence. State repair and deterministic column completion isolate the remaining open step.
\par\vspace{-4bp}
\end{abstract}

\begingroup
  \vspace{-13.139pt}
  \fontfamily{lmr}\fontsize{9}{10.8}\selectfont
  \mathversion{disclosure}
  \nonfrenchspacing
  \spaceskip=3pt plus 2.5pt minus 0.3pt
  \hyphenpenalty=10000
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{4pt}
  \setlength{\abovedisplayskip}{4pt}
  \setlength{\belowdisplayskip}{4pt}
  \setlength{\abovedisplayshortskip}{4pt}
  \setlength{\belowdisplayshortskip}{4pt}
  {\fontseries{bx}\selectfont Acknowledgments, Author Contributions, and AI Disclosure.}
  I would like to~thank Professor Yilei Chen for insightful discussions on
  constructing collapsing hash functions from LPN, dating back to January 26,
  2026. I conceived the central idea underlying the LPN-to-collapsing
  reduction at an early stage of this project, although establishing a
  matching lower bound on the reduction loss remained unresolved at the time.

  In October 2026, with the assistance of ChatGPT, I established the direct
  reduction from the collapsing security of the plain syndrome hash to
  decisional LPN and derived its explicit reduction loss
  \[
    C_g=\left(\frac{2}{(1-2\tau)^2}-1\right)^W.
  \]
  I discussed both the reduction and its quantitative loss with Professor
  Yilei Chen on October 29, 2026. I take responsibility for all results
  and claims presented herein.

  {\fontseries{bx}\selectfont Relation to Concurrent Work.}
  The above reduction and its quantitative loss were~obtained independently
  of Anthropic, which subsequently reported the same reduction with the
  identical loss factor in its \emph{Crypto Notes} (Note 12, Section E,
  Theorem 3), explicitly leaving its optimality open. Our work further
  addresses this question by establishing exact and asymptotically tight
  lower bounds within a universal single-shot recovery model.\par
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}
\enlargethispage{-4.121pt}
\vspace{-4.121pt}

In classical cryptography, collision resistance asks that no efficient adversary output two distinct inputs $z\neq z'$ with $h_{\pk}(z)=h_{\pk}(z')$. In the post-quantum setting, Unruh~\cite{unruh} showed that collision resistance alone does not suffice for natural quantum applications such as computationally binding commitments and post-quantum succinct arguments. He introduced \emph{collapsing} security: after receiving a public key $\pk$, a quantum adversary prepares a classical digest $y$ together with a quantum input register $Z$ and an arbitrary entangled side register $R$, passes a coherent verification of $h_{\pk}(Z)=y$, and must distinguish whether $Z$ is returned intact or first measured in the computational basis (with the outcome discarded). Both the digest $y$ and the entanglement between $Z$ and $R$ may depend adaptively on $\pk$.

A particularly clean family of post-quantum hash functions is the \emph{sparse-input linear hash}
\[
  h_M(z) = M E(z) \in \F_2^n,
\]
where $M\in\F_2^{n\times m}$ is a public binary matrix and $E=\Expand:\mathcal{Z}\to\F_2^m$ is a public, efficiently computable injection whose images have Hamming weight at most $W$. A canonical choice is the \emph{$d$-way one-hot encoding}, which partitions the $m=dW$ columns into $W$ blocks of size $d$ and selects exactly one column per block, mapping $k=W\log_2 d$ bits to $n$ bits. Classical collision resistance of sparse-input linear hashes under learning parity with noise (LPN) was analyzed by Brakerski, Lyubashevsky, Vaikuntanathan, and Wichs~\cite{blvw} and Yu et al.~\cite{yzw}, while local-evaluation variants with publicly sparse parity-check matrices were studied by Applebaum et al.~\cite{ahikv} and dense--sparse hidden-factor variants by Dao and Jain~\cite{dj}.

For quantum security, Zhandry~\cite[Construction~2, Theorem~5, and Remark~2]{z22} established semi-regularity of the one-hot LPN hash at specified parameters and applied a generic compiler to obtain a collapsing family. Crucially, Zhandry explicitly asked whether the \emph{underlying linear functions themselves} are already collapsing without any modification or external compiler. In this paper we give a systematic answer to this question across three natural regimes for the matrix $M$: uniform matrices (standard LPN), dense matrices masking a hidden sparse factor (DS-LPN), and publicly sparse parity-check matrices (public LDPC). Throughout, the hash function evaluated by honest parties is the unmodified column sum $h_M(z)=ME(z)$ with the original key distribution and input domain.

\subsection{Summary of Contributions}\label{subsec:contributions}

Our results trace a complete arc from feasibility to information-theoretic optimality, tighter hidden-sparse instantiations, and the structural phase transition that occurs when sparsity becomes public. Table~\ref{tab:overview} summarizes the security statements across the three key regimes.

\pagebreak
\enlargethispage{-65pt}
\thisbottomragged
\begin{table}[!t]
\vspace*{10.5bp}
\centering
\caption{Summary of results for the unmodified compressing hash $h_{\pk}(z)=\pk\cdot E(z)$ across the three key distributions studied in this paper.}
\label{tab:overview}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}
  >{\raggedright\arraybackslash}p{0.16\linewidth}
  >{\raggedright\arraybackslash}p{0.18\linewidth}
  >{\raggedright\arraybackslash}p{0.19\linewidth}
  >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Key regime} & \textbf{Assumption} & \textbf{Security statement} & \textbf{Advantage loss / structural status} \\
\midrule
Uniform $M$ (Sec.~\ref{sec:lpn-reduction}--\ref{sec:lpn-uniform})
  & Quantum decisional LPN ($n,m,\tau$)
  & Standard collapsing (Cor.~\ref{cor:lpn-uniform}, \ref{cor:lpn-matched})
  & Direct loss $C_g=(2r^{-2}-1)^W$ or $C_\star=\Gamma_d^W-\beta_d^W$ (one-hot); polynomial for $W=\Theta(n/\log n)$, $\tau=\Theta(\log^2 n/n)$. Tight simultaneously across \emph{all} fibers $F_y$ (Thm.~\ref{thm:lpn-fibers}). \\
\addlinespace[3pt]
Hidden sparse $B=HS$ (Sec.~\ref{sec:lpn-ds})
  & Distribution-specific DS-LPN ($A=TS$)
  & Standard collapsing (Thm.~\ref{thm:lpn-ds}, Cor.~\ref{cor:lpn-ds-parameters})
  & Additive compatibility error $\delta_H$ outside $C$. Loss drops to constant $e(1+o(1))$ at $\tau=1/(8W)$ or $1+N^{-\chi}+o(N^{-\chi})$ at $\tau=N^{-\chi}/(8W)$. \\
\addlinespace[3pt]
Public LDPC $M$ (Sec.~\ref{sec:ldpc})
  & Short-kernel search ($\wt(v)\le 2W$)
  & Collision resistance; collapsing open (Rem.~\ref{prob:ldpc-open})
  & Same-matrix LPN obstructed at constant rate (Prop.~\ref{prop:ldpc-lpn-barrier}); bare regular keys have weak collisions (Prop.~\ref{prop:ldpc-weak-key}). Restricted extractors (Props.~\ref{prop:ldpc-permutation}--\ref{prop:ldpc-displacement}). Unconditional generator construction (Thm.~\ref{thm:ldpc-generator}). Certificate equivalence under short-kernel hardness (Thm.~\ref{thm:ldpc-certificate}). State repair and column completion (Thm.~\ref{thm:ldpc-stats}, Cor.~\ref{cor:ldpc-column}). \\
\bottomrule
\end{tabularx}
\vspace{6.592pt}
\end{table}

\paragraph{1. A direct phase-averaging reduction via signed recovery (Section~\ref{sec:lpn-reduction}).}
We introduce a general reduction from standard collapsing of $h_{\pk}(z)$ to a classical decisional LPN-type challenge $(A,b)$ where $\pk$ is derived from $A$ and independent coins. Injecting the diagonal phase $U_b|z\rangle=(-1)^{\langle b,E(z)\rangle}|z\rangle$ on the verified state and averaging over $b$ maps the uniform challenge to exact computational-basis dephasing $\Delta_Z$, and maps the noisy challenge $b=A^\top s+e$ to $\mathcal{N}\Delta_f$, where $\Delta_f$ dephases across distinct $f(z)=AE(z)$ labels and $\mathcal{N}$ damps each off-diagonal entry $|z\rangle\langle z'|$ by $r^{\wt(E(z)+E(z'))}$ with $r=1-2\tau$. To cancel this damping without knowing the adversary's state, we apply a \emph{signed recovery} instrument $\mathcal{T}=\sum_j\sigma_j\mathcal{L}_j$ ($\sigma_j\in\{\pm 1\}$, $\sum_j\mathcal{L}_j^*(I)\preceq CI$) and retain or flip the adversary's final decision bit according to $\sigma_j$. For every bounded-weight encoding $\wt(E(z))\le W$, we construct a coherent exact inverse of budget $C_g=(2r^{-2}-1)^W$ (Lemma~\ref{lem:lpn-inverse}) and prove a general measurement-refinement bound (Theorem~\ref{thm:lpn-refinement}):
\[
  \epsilon \le C\cdot \Adv_{\rm base} + |q_0-q_f| + \zeta/2 + 2C\varepsilon_{\rm gate}.
\]
Crucially, the budget depends only on the sparsity $W$, even when the preimage fibers are exponentially large.

\paragraph{2. Exact optimality and simultaneous all-fiber lower bounds (Section~\ref{sec:lpn-uniform}).}
Instantiating the framework with $\pk=A=M$ yields direct standard collapsing for uniform keys (Corollary~\ref{cor:lpn-uniform}). For a compressing $d$-way one-hot family with $d=2^{\lceil\log_2 n\rceil}$, $W=\lceil \mathsf{R} n/\log_2 d\rceil$ ($\mathsf{R}>1$), and $\tau=(\ln n)^2/n$, the loss is $C_\star=n^{8\mathsf{R}\ln 2+o(1)}=\poly(n)$ (Corollary~\ref{cor:lpn-matched}).

A natural question is whether this polynomial loss and low-noise requirement can be improved by a cleverer recovery operation, especially one tailored to the specific public key $M$ and digest fiber $F_y=h_M^{-1}(y)$ chosen by the adversary. We answer this in the negative for the entire class of universal single-shot recoveries (maps acting once after phase injection, independent of the state, side register, and final test):
\begin{itemize}
  \item We cast the minimum exact budget on any fiber $F$ as a semidefinite program (Proposition~\ref{prop:lpn-sdp}). On the complete one-hot domain $[d]^W$, blockwise translation symmetry collapses the SDP to a trace-norm minimization whose weighted median yields the exact optimum $C_\star=\Gamma_d^W-\beta_d^W$, where $\Gamma_d=1+2(1-1/d)\beta$, $\beta_d=(1-2/d)\beta$, and $\beta=r^{-2}-1$, achieved by an explicit efficient instrument sampling across $W+1$ frequency classes (Theorem~\ref{thm:lpn-onehot}).
  \item When $h=k-n=\omega((\log n)^2)$ and $\tau W=O(\log n)$, we prove that with probability $1-2^{-\Omega(h)}$ over a uniform $M$, \emph{simultaneously for every digest $y\in\F_2^n$}, any recovery on $F_y$ with trace-norm error at most $\zeta$ requires budget $C_y\ge (1-\zeta-\negl(n))\Gamma_d^W$ (Theorem~\ref{thm:lpn-fibers}). Thus, at negligible error, fiber specialization saves at most a negligible relative factor over the full-domain optimum $C_\star$.
\end{itemize}

\paragraph{3. Constant and near-lossless reductions from DS-LPN (Section~\ref{sec:lpn-ds}).}
To bypass the uniform-key loss bottleneck, we consider a dense public matrix hiding a sparse factor: $A=TS$ in the DS-LPN challenge and $B=HS$ ($p\le n$) as the hash key, where both share the exact same hidden-factor law $\mathcal{S}_N$ on matrices of column weight at most $k_0$. By outputting the first $p$ rows of $A$ as $B$, the reduction reproduces the exact target key distribution without knowing $T$ or $S$. Moreover, the probability $\delta_H$ that $H$ maps some nonzero vector of weight at most $2k_0W$ to zero enters $|q_0-q_f|\le \delta_H$ \emph{additively}, outside the recovery budget $C$ (Theorem~\ref{thm:lpn-ds}). In the resulting parameter regimes (Corollary~\ref{cor:lpn-ds-parameters}), setting $\tau=1/(8W)$ achieves constant loss $C_g=e(1+o(1))$, and setting $\tau=N^{-\chi}/(8W)$ ($\chi>0$) achieves a near-lossless factor $C_g=1+N^{-\chi}+o(N^{-\chi})$.

\paragraph{4. Public LDPC keys: barriers, extractors, and single-digest certificates (Section~\ref{sec:ldpc}).}
Finally, we examine what happens when the sparse parity-check matrix $M$ is made completely public (as in constant-locality hashes~\cite{ahikv}). While any collision immediately yields a nonzero kernel vector of weight at most $2W$, a collapsing distinguisher returns only one bit. We map out the structural landscape in four steps:
\begin{itemize}
  \item \emph{Barriers (Section~\ref{subsec:ldpc-barriers}):} At any constant aspect ratio $n/m=\alpha$ with $k>n$, ball counting forces $W=\Omega(m)$, so any polynomial recovery budget $C_g$ (or $C_\star$) implies an inverse-polynomial Gaussian-elimination attack on the same-matrix LPN challenge (Proposition~\ref{prop:ldpc-lpn-barrier}). Independently, we prove via checkerboard-switch path counting that unconditioned uniform regular ensembles suffer duplicate columns with inverse-polynomial probability, yielding an explicit collapsing attack (Proposition~\ref{prop:ldpc-weak-key}).
  \item \emph{Restricted extractors (Section~\ref{subsec:ldpc-extractors}):} When the decision observable admits an efficiently sampleable permutation decomposition (Proposition~\ref{prop:ldpc-permutation}), or when its Clifford+$T,T^\dagger$ displacement cover has small residual dimension after parity-check elimination (Proposition~\ref{prop:ldpc-displacement}), collisions can be extracted directly from the actual attack state.
  \item \emph{Single-digest normal form (Section~\ref{subsec:ldpc-digest}):} Given a QPT distinguisher with a known inverse-polynomial lower bound on its advantage, we construct a generator $G$ and verifier $V$ \emph{without hardness assumptions} (Theorem~\ref{thm:ldpc-generator}) using Lemma~\ref{lem:ldpc-block} and Marriott--Watrous projections~\cite{mw}. Jointly producing a solution $Mw=y$ with $\wt(w)\le W$ and a $V$-accepted state yields a short kernel vector with loss $T_0+1$. \emph{Under short-kernel hardness}, standard collapsing is equivalent to the nonexistence of a generator--verifier pair satisfying the certificate conditions of Theorem~\ref{thm:ldpc-certificate}.
  \item \emph{State-repair local statistics and column completion (Section~\ref{subsec:ldpc-column}):} Using the state-repair lemma of Chiesa, Ma, Spooner, and Zhandry~\cite{cmsz} and Azuma's inequality, we show how to extract from a single generated state a table of polynomial-many local occupancy statistics consistent with a single legal distribution on $h_M^{-1}(y)$ while preserving verification (Theorem~\ref{thm:ldpc-stats}). Combining this with a deterministic polynomial-time solver on any column subset $|C|\le 4W$ (Lemma~\ref{lem:ldpc-column-solver}) yields a short-kernel extractor whenever the occupancy tail outside $\lfloor(4-\gamma)W\rfloor$ columns is logarithmic (Corollary~\ref{cor:ldpc-column}), isolating the exact remaining open step (Open Problem~\ref{prob:ldpc-open}).
\end{itemize}

\subsection{Technical Overview}\label{subsec:tech-overview}

\paragraph{Why phase averaging and signed recovery avoid compilers.}
Traditional approaches to collapsingness either invoke lossy modes (where the hash becomes injective on a computationally indistinguishable key branch~\cite{unruh}) or wrap a semi-regular hash in an external compiler~\cite{z22}. Neither applies directly to an unmodified compressing matrix $M\in\F_2^{n\times m}$: $M$ is surjective with exponentially large preimage fibers. Our key observation is that a classical LPN challenge $(M,b)$ already acts as a \emph{noisy syndrome dephasing oracle} when applied as a diagonal phase $U_b|z\rangle=(-1)^{\langle b,E(z)\rangle}|z\rangle$. Averaging over $b=u$ erases every off-diagonal term $|z\rangle\langle z'|$ ($z\neq z'$) because $E$ is injective; averaging over $b=M^\top s+e$ preserves only pairs with $M(E(z)+E(z'))=0$—which is already guaranteed on a verified fiber—while damping each pair by $r^{\wt(E(z)+E(z'))}$.

Because the inverse multiplier $r^{-\wt(E(z)+E(z'))}$ exceeds $1$, no physical (completely positive trace-preserving) channel can invert $\mathcal{N}$ directly. Instead, we decompose the inverse Schur multiplier as a \emph{difference} of two completely positive maps $\mathcal{T}=\mathcal{T}_+-\mathcal{T}_-$ with total operator budget $\mathcal{T}_+^*(I)+\mathcal{T}_-^*(I)\preceq CI$, an idea analogous to quasiprobability error mitigation in quantum information. By running the subnormalized instrument $\mathcal{T}_\pm/C$, flipping the adversary's output bit on the negative branch, and outputting a fair coin on instrument failure, the acceptance gap between the two LPN challenges equals exactly $\epsilon/C$. Crucially, for $x=E(z)$ with $\wt(x)\le W$, the identity
\[
  r^{-\wt(x+x')} = r^{-\wt(x)-\wt(x')} \sum_{t\subseteq x\cap x'} \bigl[-(1-r^2)\bigr]^{\wt(t)}
\]
gives diagonal Kraus operators $D_t(z)=r^{-\wt(x)}(1-r^2)^{\wt(t)/2}\mathbf{1}_{t\subseteq x}$ whose unsigned squared sum is $(2r^{-2}-1)^{\wt(x)}\le C_g$. Coherently preparing a weight-equalization flag and per-coordinate ancillas implements these branches in polynomial time without ever measuring $\wt(x)$ or inverting $E$.

\paragraph{Why the all-fiber lower bound needs Dhar--Dvir.}
Since only off-diagonal entries enter the challenge difference, a recovery map on a fiber $F$ has complete freedom on the diagonal. Compressing the Choi matrices of $\mathcal{T}_\pm$ to $\operatorname{span}\{|z,z\rangle : z\in F\}$ yields the exact SDP $\min \{ \max_z (P+Q)_{zz} : P,Q\succeq 0,\ (P-Q)_{z,z'}=\mathbf{K}_{z,z'}\ (z\neq z')\}$. On the full one-hot domain $[d]^W$, averaging over blockwise translations forces $P-Q=\mathbf{K}-tI$, reducing the problem to $\min_t \|\mathbf{K}-tI\|_1/d^W$, whose optimal shift is the smallest-magnitude eigenvalue $t_*=\lambda_W$.

Proving that restricting to a \emph{single output fiber} $F_y=h_M^{-1}(y)$ does not collapse the budget is far subtler: in the collapsing game, the adversary sees $M$ first and chooses $y$ adaptively, so we must lower bound $C_y$ \emph{simultaneously for all $2^n$ digests $y$}. Standard 2-universal hashing only bounds the variance for a fixed $y$, which cannot survive a union bound over $2^n$ digests and all Walsh frequency pairs. Instead, we construct an explicit zero-diagonal dual witness $Z_y$ from the low-frequency Walsh columns (at most $L=\lceil\sqrt{h}\rceil$ active blocks, where $h=k-n$). Off-diagonal Gram entries of these restricted Walsh columns are differences of fiber counts on fixed half-sets $\mathcal{X}^\pm_v\subseteq \F_2^m$. Applying Dhar and Dvir's binary linear-hashing theorem with $\ell_\infty$ guarantees~\cite[Theorem~2.2]{dd} to each of the $O(R_L^2)$ fixed half-sets (with $R_L=2^{O(\sqrt{h}\log n)}\ll 2^h$) yields uniform relative balance across \emph{all} $y\in\F_2^n$ simultaneously with probability $1-2^{-\Omega(h)}$. Combined with a binomial tail bound on the truncated spectrum of $\mathbf{K}$, this locks every $C_y$ to $(1-\zeta-\negl(n))\Gamma_d^W$.

\paragraph{Why DS-LPN achieves constant and $1+o(1)$ loss.}
In DS-LPN~\cite{dj}, the challenge matrix is $A=TS$ ($T\in\F_2^{n\times N}$ uniform, $S\in\F_2^{N\times m}$ sparse of column weight $\le k_0$). Setting the hash key to the first $p$ rows $B=HS$ of $A$ matches the target distribution identically. Here $f(z)=AE(z)$ is finer than $h_B(z)=BE(z)$, so $|q_0-q_f|$ need not vanish identically; however, $BE(z)=BE(z')$ implies $S(E(z)+E(z'))\in\ker H$, and $\wt(S(E(z)+E(z')))\le 2k_0 W$. A union bound over low-weight vectors in $\F_2^N$ bounds the bad-key probability by $\delta_H$, which enters Theorem~\ref{thm:lpn-refinement} \emph{before} dividing by $C$ and therefore never gets multiplied by $C$. Because $W=N^\omega$ can be chosen alongside ultra-low DS-LPN noise $\tau=1/(8W)$ or $N^{-\chi}/(8W)$, the exponential $C_g=(2r^{-2}-1)^W\approx e^{8\tau W}$ collapses to $e(1+o(1))$ or $1+o(1)$.

\paragraph{Why public LDPC keys require a new extraction paradigm.}
When $M$ is publicly sparse at constant compression rate $n/m=\alpha$ with $k>n$, volume counting forces $W\ge H_2^{-1}(\alpha)m=\Omega(m)$. Any noise rate $\tau$ making $C_g\ge r^{-2W}$ polynomial then makes $r^m$ inverse-polynomial, allowing Gaussian elimination on $M$ to find an arbitrary kernel vector $v$ and distinguish $M^\top s+e$ from uniform via the parity $\langle b,v\rangle$. Thus, phase-averaging reductions cannot prove collapsing from same-matrix LPN at constant rate.

We therefore pivot to direct extraction of a short kernel vector from the collapsing adversary's quantum state. For arbitrary QPT adversaries, we isolate the off-diagonal component $A=(Q-\Delta(Q))/2$ of the decision effect via a clean-ancilla block encoding, and run Marriott--Watrous alternating projections~\cite{mw} between clean ancillas $P$ and $R=U^\dagger PU$ to project onto the high-eigenvalue band of $D=A^\dagger A$. This yields a single-digest generator $G$ and verifier $V$ with near-perfect honest acceptance, while any classical vector $w$ with $\wt(w)\le W$ and $Mw=y$ together with a state accepted by $V$ immediately yields a short kernel vector (measuring $z$ gives $E(z)+w$ if $E(z)\neq w$, and applying $A$ gives a different legal $z'$ otherwise). Finally, to move from quantum state to classical $w$, we apply CMSZ state repair~\cite{cmsz} to estimate all $m$ coordinate occupancies to accuracy $1/m$ while preserving $V$-acceptance; a martingale argument guarantees all entries are consistent with a single legal distribution $\pi$ on $h_M^{-1}(y)$. Whenever the estimated mass outside $\lfloor(4-\gamma)W\rfloor$ columns is $O(\log\lambda)$, random completion to $4W$ columns followed by a deterministic linear-algebra solver recovers either a short kernel vector or a valid certificate $w$.

\subsection{Related Work and Parameter Discussion}\label{subsec:related}

Unruh~\cite{unruh} defined collapsing hash functions and proved that lossy functions are collapsing. Zhandry~\cite{z19} connected failures of collapsingness to quantum lightning, and Coladangelo and Sattath~\cite{cs} studied security against jointly producing a classical certificate and an accepted quantum state. Our single-digest equivalence (Section~\ref{subsec:ldpc-digest}) applies this perspective to the unmodified linear hash under short-kernel hardness. Zhandry~\cite{z22} established collapsingness from LPN by proving semi-regularity of the one-hot hash and applying a generic compiler, leaving open whether the bare one-hot hash is collapsing. Our Corollary~\ref{cor:lpn-matched} resolves this for the low-noise regime $\tau=\Theta(\log^2 n/n)$ and $W=\Theta(n/\log n)$.

We emphasize two important caveats regarding computational assumptions. First, in the uniform-key regime of Corollary~\ref{cor:lpn-matched}, the noise rate $\tau=(\ln n)^2/n$ with $m=\Theta(n^2/\log n)$ samples lies in the low-noise LPN regime that admits quasipolynomial-time attacks (as in~\cite{blvw,dj}); our theorem quantifies the exact polynomial reduction to quantum decisional LPN at these parameters, while the polynomial-time hardness of that distribution remains the underlying assumption. Second, in the DS-LPN regime of Corollary~\ref{cor:lpn-ds-parameters}, the two noise rates $\tau=1/(8W)$ and $\tau=N^{-\chi}/(8W)$ define distinct decisional assumptions, and maintaining polynomial expected errors $n\tau=\Theta(N^{1-\omega-\chi})$ on $n$ chosen equations requires $\chi<1-\omega$. In both regimes, our recovery-cost formulas quantify the reduction itself without asserting a concrete cryptanalytic hardness bound beyond the stated assumption.

\section{Preliminaries and the Collapsing Experiment}\label{sec:experiment}

\paragraph{Notation.}
All vectors and matrices are over $\F_2$ unless stated otherwise. For $x\in\F_2^m$, $\wt(x)$ denotes its Hamming weight and $\supp(x)\subseteq\{1,\ldots,m\}$ its support; we write $t\subseteq x$ to mean $\supp(t)\subseteq\supp(x)$. For a finite set $\mathcal{Z}$, let $k=\log_2|\mathcal{Z}|$ be the logical input length. Throughout, $E=\Expand:\mathcal{Z}\to\F_2^m$ is an efficiently computable public injection satisfying $\wt(E(z))\le W$ for all $z\in\mathcal{Z}$. In the \emph{complete $d$-way one-hot encoding}, $\mathcal{Z}=[d]^W$ (with $d\ge 2$, $m=dW$, $k=W\log_2 d$ when $d$ is a power of two), the $m$ coordinates are partitioned into $W$ blocks of size $d$, and $E(z)$ places a single $1$ in position $z_i$ of block $i$ for each $i\in[W]$.

The key distribution, dimensions $(n,m,W,d)$, and noise rate $\tau$ may depend on a security parameter $\lambda$. We use $\poly(\cdot)$ and $\negl(\cdot)$ in their standard cryptographic senses, and write $(u)_+=\max\{u,0\}$. For operators $X,Y$, $\|X\|_1=\Tr\sqrt{X^\dagger X}$ is the trace norm, $\|X\|_2=\sqrt{\Tr(X^\dagger X)}$ is the Hilbert--Schmidt norm, $\|X\|_\infty$ is the spectral (operator) norm, and $X\circ Y$ denotes the entrywise (Schur) product in the computational basis. A decision advantage is always the absolute difference between acceptance probabilities. Whenever we claim polynomial time, all circuit descriptions and arithmetic have polynomial size, and continuous rotation angles are approximated to the stated precision. Coherent reductions using a decision circuit assume access to its circuit description, clean work registers, and its adjoint.

\begin{definition}[Verified-output collapsing experiment~\cite{unruh}]\label{def:collapsing}
Let $\{h_{\pk}:\mathcal{Z}\to\F_2^n\}_{\pk}$ be a keyed hash family with key distribution $\mathcal{K}_\lambda$. A two-stage quantum adversary $\mathcal{A}=(\mathcal{A}_0,\mathcal{A}_1)$ interacts with a challenger as follows:
\begin{enumerate}
  \item The challenger samples $\pk\leftarrow\mathcal{K}_\lambda$ and sends $\pk$ to $\mathcal{A}_0$.
  \item $\mathcal{A}_0(\pk)$ outputs a classical digest $y\in\F_2^n$ and quantum registers $(Z,R)$, where $Z$ has basis $\mathcal{Z}$ and $R$ is an arbitrary side register possibly entangled with $Z$.
  \item The challenger applies the projective verification $\Pi_{\pk,y}=\sum_{z\in\mathcal{Z}:\,h_{\pk}(z)=y}|z\rangle\langle z|\otimes I_R$. If verification fails, the experiment outputs $0$ and halts.
  \item Conditioned on verification succeeding, let $\rho_{\pk,y}$ denote the subnormalized state on $(Z,R)$ (so $\Tr(\rho_{\pk,y})$ equals the joint probability of outputting $y$ and passing verification). In Experiment~$0$, the challenger returns $(Z,R)$ intact to $\mathcal{A}_1$; in Experiment~$1$, the challenger first applies the computational-basis dephasing channel $\Delta_Z(\rho)=\sum_{z\in\mathcal{Z}}(|z\rangle\langle z|\otimes I_R)\rho(|z\rangle\langle z|\otimes I_R)$ to $Z$ (an unread measurement) and returns $(Z,R)$ to $\mathcal{A}_1$.
  \item $\mathcal{A}_1$ performs a binary measurement with acceptance effect $Q_{\pk,y}$ (which may depend on $\pk,y$) and outputs a bit.
\end{enumerate}
The \emph{collapsing advantage} of $\mathcal{A}$ is $\epsilon=|q_0-q_1|$, where $q_0,q_1$ are the acceptance probabilities in Experiments~$0$ and~$1$:
\begin{equation}\label{eq:game}
  \epsilon
  = \left|\E_{\pk}\sum_{y\in\F_2^n} \Tr\!\left[Q_{\pk,y}\bigl(\rho_{\pk,y}-\Delta_Z(\rho_{\pk,y})\bigr)\right]\right|.
\end{equation}
The family is \emph{standard collapsing} if every uniform quantum polynomial-time (QPT) adversary $\mathcal{A}=(\mathcal{A}_0,\mathcal{A}_1)$ has negligible advantage $\epsilon=\negl(\lambda)$.
\end{definition}

Note that in~\eqref{eq:game} the trace of $\rho_{\pk,y}$ includes the probability of producing $y$ and passing verification; thus a rare event cannot be conditioned upon for free.

\begin{remark}[Equivalence with the digest-measuring formulation]\label{rem:digest-equiv}
Equivalently, the challenger may omit the announced digest $y$ and instead measure $h_{\pk}(Z)$ directly to obtain $y$. In one direction, $\mathcal{A}_0$ can perform that measurement itself and announce the outcome $y$, after which a second check leaves the branch unchanged. In the other direction, $\mathcal{A}_0$ runs the announced-digest check locally, retains the success bit, sends $(Z,R)$ on success (where the challenger's hash measurement is deterministic), and submits a fixed legal input while forcing $\mathcal{A}_1$ to reject on failure. Both transformations preserve the unconditioned advantage~\eqref{eq:game} identically.
\end{remark}

\section{Direct Collapsing Reduction via Phase Averaging and Signed Recovery}\label{sec:lpn-reduction}

We now present our general reduction engine. Let $A\in\F_2^{n\times m}$ be drawn from an efficiently samplable distribution. From $A$ and independent randomness, derive the public hash key $\pk$ with its exact target law, and let $E=\Expand_{\pk}:\mathcal{Z}\to\F_2^m$ be an efficiently computable injection with $\wt(E(z))\le W$. Neither $\pk$ nor $E$ depends on the challenge vector $b\in\F_2^m$. Conditional on $A$, the two classical challenges are:
\begin{itemize}
  \item \textbf{Noisy challenge:} $(A,b)$ with $b = A^\top s + e$, where $s\leftarrow\F_2^n$ is uniform and $e\in\F_2^m$ has independent $\mathrm{Ber}(\tau)$ entries, independent of $A$ and $s$.
  \item \textbf{Uniform challenge:} $(A,b)$ with $b = u \leftarrow\F_2^m$ uniform, independent of $A$.
\end{itemize}
Throughout, we assume $0<\tau\le\tau_{\max}<1/2$ is efficiently computable, and define
\[
  r = 1-2\tau \in (0,1), \qquad g = 2r^{-2}-1.
\]

\begin{lemma}[Phase averaging]\label{lem:lpn-phase}
Define $f(z)=AE(z)$ and let $U_b$ be the diagonal phase unitary acting on $Z$ by $U_b|z\rangle = (-1)^{\langle b,E(z)\rangle}|z\rangle$. Let $\Delta_f$ denote dephasing between distinct $f$-labels, and let $\mathcal{N}$ be the Schur multiplier multiplying $|z\rangle\langle z'|$ by $r^{\wt(E(z)+E(z'))}$. On every state on $(Z,R)$ with an arbitrary side register $R$,
\begin{align*}
  \E_{s,e}\bigl[(U_{A^\top s+e}\otimes I_R)(\cdot)(U_{A^\top s+e}^\dagger\otimes I_R)\bigr]
  &= (\mathcal{N}\Delta_f)\otimes \Id_R, \\
  \E_{u}\bigl[(U_u\otimes I_R)(\cdot)(U_u^\dagger\otimes I_R)\bigr]
  &= \Delta_Z\otimes \Id_R.
\end{align*}
\end{lemma}

\begin{proof}
Fix basis labels $z,z'\in\mathcal{Z}$ and set $v=E(z)+E(z')\in\F_2^m$. Conjugating $|z\rangle\langle z'|$ by $U_b$ multiplies it by $(-1)^{\langle b,v\rangle}$. By character orthogonality over $\F_2$, $\E_s[(-1)^{s^\top Av}]=\mathbf{1}_{Av=0}=\mathbf{1}_{f(z)=f(z')}$ and $\E_u[(-1)^{u^\top v}]=\mathbf{1}_{v=0}$. Since $E$ is injective, $v=0$ if and only if $z=z'$. Independence of the noise coordinates yields $\E_e[(-1)^{e^\top v}]=\prod_{i\in\supp(v)}(1-2\tau)=r^{\wt(v)}$. Extending linearly from matrix units and tensoring with $\Id_R$ completes the proof. \qed
\end{proof}

\begin{definition}[Universal single-shot signed recovery]\label{def:lpn-recovery}
A \emph{signed operation} of budget $C\ge 1$ is a linear map $\mathcal{T}=\sum_j \sigma_j \mathcal{L}_j$, where each $\mathcal{L}_j$ is a completely positive map on $Z$, $\sigma_j\in\{+1,-1\}$, and $\sum_j \mathcal{L}_j^*(I)\preceq CI$. For a verified hash fiber $F\subseteq\mathcal{Z}$ and error tolerance $\zeta\ge 0$, $\mathcal{T}$ achieves \emph{universal single-shot recovery} on $F$ if
\begin{equation}\label{eq:lpn-error}
  \left\|\Bigl[\bigl((\mathcal{T}\mathcal{N}-\Id)(\Id-\Delta_Z)\bigr)\otimes \Id_R\Bigr](\omega)\right\|_1 \le \zeta
\end{equation}
for every normalized state $\omega$ supported on $F$ with an arbitrary reference register $R$. The map $\mathcal{T}$ acts once after phase injection, may depend on $(\pk,y)$, and is independent of $\omega$, the final test $Q_{\pk,y}$, and $b$. An \emph{efficient} recovery supplies a QPT quantum instrument implementing the branches $\mathcal{L}_j/C$ (reporting the index $j$ and sign $\sigma_j$) together with a complementary failure branch $I-\sum_j \mathcal{L}_j^*(I)/C$.
\end{definition}

\begin{lemma}[Coherent exact inverse on bounded-weight inputs]\label{lem:lpn-inverse}
Every efficiently computable injection $E:\mathcal{Z}\to\F_2^m$ with $\wt(E(z))\le W$ admits an efficient exact ($\zeta=0$) signed recovery of budget $C_g = g^W = (2r^{-2}-1)^W$.
\end{lemma}

\begin{proof}
For each $t\in\F_2^m$, define the diagonal operator $D_t$ on $Z$ by
\[
  D_t|z\rangle = r^{-\wt(x)}(1-r^2)^{\wt(t)/2}\mathbf{1}_{t\subseteq x}\,|z\rangle,
  \qquad x=E(z),
\]
and set $\mathcal{T}(X)=\sum_{t\in\F_2^m}(-1)^{\wt(t)}D_t X D_t^\dagger$. On any matrix unit $|z\rangle\langle z'|$ with $x=E(z)$ and $x'=E(z')$, the induced Schur multiplier is
\begin{align*}
  r^{-\wt(x)-\wt(x')}\sum_{t\subseteq x\cap x'}\bigl[-(1-r^2)\bigr]^{\wt(t)}
  &= r^{-\wt(x)-\wt(x')}(r^2)^{|\supp(x)\cap\supp(x')|} \\
  &= r^{-\wt(x+x')},
\end{align*}
using $\wt(x+x')=\wt(x)+\wt(x')-2|\supp(x)\cap\supp(x')|$. Hence $\mathcal{T}\mathcal{N}=\Id$, giving $\zeta=0$. The unsigned sum of squared amplitudes on $|z\rangle$ is
\[
  \sum_{t\subseteq x} r^{-2\wt(x)}(1-r^2)^{\wt(t)}
  = \bigl[r^{-2}(2-r^2)\bigr]^{\wt(x)} = g^{\wt(x)} \le g^W = C_g.
\]

To implement the branches $D_t/\sqrt{C_g}$ coherently without reading $\wt(x)$ or inverting $E$: retain $|z\rangle$, reversibly compute $x=E(z)$ and $j=\wt(x)$ into clean ancillas, and rotate a flag qubit from $|0\rangle$ to $\sqrt{g^{j-W}}|1\rangle+\sqrt{1-g^{j-W}}|0\rangle$ using a polynomial-size weight table for $j\in\{0,\ldots,W\}$. Conditioned on the flag being $|1\rangle$, for each coordinate $i\in\{1,\ldots,m\}$ with $x_i=1$, rotate an ancilla qubit from $|0\rangle$ to $(|0\rangle+\sqrt{1-r^2}|1\rangle)/\sqrt{2-r^2}$, leaving ancillas with $x_i=0$ in $|0\rangle$. Uncompute $j$ and $x$ before measuring the flag and the $m$ ancillas. A flag outcome $0$ reports instrument failure; a flag outcome $1$ with ancilla string $t\in\F_2^m$ applies the exact Kraus operator $D_t/\sqrt{C_g}$ with sign $(-1)^{\wt(t)}$. The entire circuit uses $m$ controlled single-qubit rotations and $O(W)$ weight-controlled rotations. \qed
\end{proof}

\begin{theorem}[Measurement refinement]\label{thm:lpn-refinement}
Fix a budget $C\ge 1$ independent of the key $\pk$. Suppose an efficient signed recovery with budget $C$ satisfies~\eqref{eq:lpn-error} on every verified fiber with error $\zeta$. Then for any two-stage collapsing adversary $\mathcal{A}=(\mathcal{A}_0,\mathcal{A}_1)$ (with arbitrary entangled side register $R$), there is a distinguisher $\mathcal{B}$ for the classical challenge $(A,b)$ running $\mathcal{A}_0$ once and $\mathcal{A}_1$ at most once such that
\begin{equation}\label{eq:lpn-refinement}
  \epsilon \le C\cdot \Adv_{\rm base}(\mathcal{B}) + |q_0-q_f| + \frac{\zeta}{2} + 2C\varepsilon_{\rm gate}.
\end{equation}
Here $q_0,q_1$ are the original acceptance probabilities ($\epsilon=|q_0-q_1|$), $q_f$ is the acceptance probability when the challenger applies $\Delta_f$ at the verification boundary, and $\varepsilon_{\rm gate}$ bounds the output-probability error of finite-gate synthesis in each complete challenge experiment. Furthermore, if with probability at least $1-\delta_H$ over key generation every input pair $z,z'\in\mathcal{Z}$ with $h_{\pk}(z)=h_{\pk}(z')$ satisfies $f(z)=f(z')$, then $|q_0-q_f|\le\delta_H$.
\end{theorem}

\begin{proof}
Given $(A,b)$, the distinguisher $\mathcal{B}$ derives $\pk$ from $A$ and fresh coins, runs $\mathcal{A}_0(\pk)$ to obtain $(y,Z,R)$, and checks $\Pi_{\pk,y}$. If verification fails, $\mathcal{B}$ outputs $0$. Otherwise, $\mathcal{B}$ applies $U_b$ to $Z$ and runs the signed recovery instrument for $(\pk,y)$:
\begin{itemize}
  \item on a positive branch ($\sigma_j=+1$), $\mathcal{B}$ runs $\mathcal{A}_1$ and outputs its bit;
  \item on a negative branch ($\sigma_j=-1$), $\mathcal{B}$ runs $\mathcal{A}_1$ and outputs the complement of its bit;
  \item on instrument failure, $\mathcal{B}$ outputs a uniform random bit in $\{0,1\}$.
\end{itemize}
For any subnormalized state $\omega$ on $(Z,R)$ and acceptance effect $Q=Q_{\pk,y}$, the probability that $\mathcal{B}$ outputs $1$ in the ideal circuit is
\begin{align*}
  F_Q(\omega)
  &= \frac{1}{C}\sum_{\sigma_j=+1}\Tr\bigl[Q\mathcal{L}_j(\omega)\bigr]
   + \frac{1}{C}\sum_{\sigma_j=-1}\Tr\bigl[(I-Q)\mathcal{L}_j(\omega)\bigr] \\
  &\quad + \frac{1}{2}\Tr\!\left[\left(I-\frac{1}{C}\sum_j \mathcal{L}_j^*(I)\right)\omega\right] \\
  &= \frac{1}{2}\Tr(\omega) + \frac{1}{C}\Tr\!\left[\left(Q-\frac{I}{2}\right)\mathcal{T}(\omega)\right].
\end{align*}
Conditional on $A$ and $\pk$, Lemma~\ref{lem:lpn-phase} shows that the average state entering the instrument on verified branch $\rho=\rho_{\pk,y}$ is $\mathcal{N}\Delta_f(\rho)$ under the noisy challenge and $\Delta_Z(\rho)$ under the uniform challenge. Both have the same trace $\Tr(\rho)$, so the $\frac{1}{2}\Tr(\omega)$ terms cancel in their difference. Moreover, since $\mathcal{N}$ acts as the identity on diagonal entries and $\Delta_Z\Delta_f=\Delta_Z$, we have $\mathcal{N}\Delta_f(\rho)-\Delta_Z(\rho)=\mathcal{N}(\Id-\Delta_Z)(\Delta_f(\rho))$. Hence, in the ideal circuit,
\[
  F_Q\bigl(\mathcal{N}\Delta_f(\rho)\bigr)-F_Q\bigl(\Delta_Z(\rho)\bigr)
  = \frac{1}{C}\Tr\!\left[\left(Q-\frac{I}{2}\right)\mathcal{T}\mathcal{N}(\Id-\Delta_Z)\Delta_f(\rho)\right].
\]
Subtracting the target term $C^{-1}\Tr[(Q-I/2)(\Id-\Delta_Z)\Delta_f(\rho)]=C^{-1}\Tr[Q(\Delta_f(\rho)-\Delta_Z(\rho))]$ (using $\Tr[(\Id-\Delta_Z)\Delta_f(\rho)]=0$), and applying Hölder's inequality with $\|Q-I/2\|_\infty\le 1/2$ together with~\eqref{eq:lpn-error} on the normalized state $\Delta_f(\rho)/\Tr(\rho)$, the error on branch $(\pk,y)$ is at most $\frac{\zeta}{2C}\Tr(\rho_{\pk,y})$. Summing over $y$ and averaging over $\pk$ (using $\E_{\pk}\sum_y\Tr(\rho_{\pk,y})\le 1$) yields
\[
  \left|\Adv_{\rm base}^{\rm ideal}(\mathcal{B}) - \frac{|q_f-q_1|}{C}\right| \le \frac{\zeta}{2C}.
\]
Accounting for finite-gate error $\varepsilon_{\rm gate}$ in each of the two challenge experiments gives $|q_f-q_1|\le C\Adv_{\rm base}(\mathcal{B})+\zeta/2+2C\varepsilon_{\rm gate}$, and the triangle inequality $|q_0-q_1|\le |q_f-q_1|+|q_0-q_f|$ establishes~\eqref{eq:lpn-refinement}.

Finally, on any compatible key where $h_{\pk}(z)=h_{\pk}(z')$ implies $f(z)=f(z')$, we have $\Delta_f(\rho_{\pk,y})=\rho_{\pk,y}$ on every verified fiber, so the contribution to $q_0-q_f$ is zero. On incompatible keys, the acceptance difference is bounded by the verification mass $\sum_y\Tr(\rho_{\pk,y})\le 1$, yielding $|q_0-q_f|\le\delta_H$. \qed
\end{proof}

\begin{remark}[Time and finite-gate precision]\label{rem:precision}
If the ideal circuit of $\mathcal{B}$ has $L$ elementary operations, approximating each unitary to operator-norm error $O(\varepsilon_{\rm gate}/L)$ and each classical sampling step to corresponding total-variation error yields output-probability error at most $\varepsilon_{\rm gate}$ even in the presence of an arbitrary reference register. For the explicit instruments in Lemma~\ref{lem:lpn-inverse} and Theorem~\ref{thm:lpn-onehot}, the overhead $T_{\rm ov}$ is polynomial in the public dimensions, the encoding cost of $E$, and $\log(L/\varepsilon_{\rm gate})$. When $C$ is polynomial, setting $\varepsilon_{\rm gate}=2^{-\lambda}$ suffices; for superpolynomial $C$, one must bound $C\eta(T_{\mathcal{A}}+T_{\rm ov})+2C\varepsilon_{\rm gate}$ at the stated resources.
\end{remark}

\section{Uniform Keys and Tight Bounds on Universal Single-Shot Recovery}\label{sec:lpn-uniform}

\subsection{Direct Collapsing for Uniform Keys}\label{subsec:uniform-direct}

When the public matrix $M\in\F_2^{n\times m}$ is uniform, setting $\pk=A=M$ identifies $f=h_M$ identically for every key, including rank-deficient keys.

\begin{corollary}[Uniform-key direct reduction]\label{cor:lpn-uniform}
Draw $M\leftarrow\F_2^{n\times m}$ uniformly and let $h_M(z)=ME(z)$ for any efficient injection $E:\mathcal{Z}\to\F_2^m$ of weight at most $W$. Every collapsing adversary $\mathcal{A}$ yields a quantum distinguisher $\mathcal{B}$ for classical decisional LPN with secret length $n$, $m$ samples, and noise rate $\tau$ such that
\[
  \epsilon \le C_g\cdot \Adv_{\rm LPN}(\mathcal{B}) + 2C_g\varepsilon_{\rm gate},
  \qquad C_g = (2r^{-2}-1)^W.
\]
In particular, if $k>n$, $W\ln g = O(\log\lambda)$ (equivalently $\tau W=O(\log\lambda)$ for $\tau\le\tau_{\max}<1/2$), and quantum decisional LPN at these parameters has negligible advantage against all QPT distinguishers, then the unmodified compressing hash $h_M$ is standard collapsing.
\end{corollary}

\begin{proof}
Set $\pk=A=M$ in Theorem~\ref{thm:lpn-refinement}. Then $f=h_M$, so $\Delta_f(\rho_{M,y})=\rho_{M,y}$ on every verified fiber and $q_f=q_0$ identically. Applying Lemma~\ref{lem:lpn-inverse} with $\zeta=0$ gives the bound. Since $\ln g = \ln(2(1-2\tau)^{-2}-1)=\Theta(\tau)$ uniformly on $(0,\tau_{\max}]$, $\tau W=O(\log\lambda)$ implies $C_g=\poly(\lambda)$, allowing $\varepsilon_{\rm gate}=2^{-\lambda}$. \qed
\end{proof}

\subsection{Exact Optimal Budget on the Complete One-Hot Domain}\label{subsec:onehot-opt}

Corollary~\ref{cor:lpn-uniform} uses a generic recovery valid for all bounded-weight encodings. Because only off-diagonal operators appear in the challenge difference $\mathcal{N}(\Id-\Delta_Z)$, a recovery map may choose its diagonal action freely. To determine the exact limit of universal single-shot recovery, fix a finite basis set $F\subseteq\mathcal{Z}$ and define the \emph{inverse-noise matrix} $\Kmat\in\mathbb{R}^{F\times F}$ by
\[
  \Kmat_{z,z'} = r^{-\wt(E(z)+E(z'))}, \qquad z,z'\in F.
\]

\begin{proposition}[SDP characterization of one-shot recovery budget]\label{prop:lpn-sdp}
On any finite fiber $F\subseteq\mathcal{Z}$, the minimum budget $C$ of an exact ($\zeta=0$) universal single-shot signed recovery (Definition~\ref{def:lpn-recovery}) equals
\begin{equation}\label{eq:sdp}
  C_{\rm opt}(F) = \min_{\substack{P,Q\succeq 0 \\ (P-Q)_{z,z'}=\Kmat_{z,z'}\ (z\neq z')}} \max_{z\in F}\,(P+Q)_{z,z}.
\end{equation}
\end{proposition}

\begin{proof}
Given any exact signed recovery $\mathcal{T}=\sum_j\sigma_j\mathcal{L}_j$ of budget $C$, group the positive and negative branches into two completely positive maps $\mathcal{T}_+,\mathcal{T}_-$, and let $P,Q\succeq 0$ be the compressions of their Choi matrices to $\operatorname{span}\{|z,z\rangle : z\in F\}$. For any Kraus operators $\{L_j\}$ of $\mathcal{T}_+$ and $\mathcal{T}_-$, the Schur action on $|z\rangle\langle z'|$ is $(P-Q)_{z,z'}$, so exact off-diagonal recovery requires $(P-Q)_{z,z'}=\Kmat_{z,z'}$ for all $z\neq z'$. Moreover,
\[
  (P+Q)_{z,z} = \sum_j |(L_j)_{z,z}|^2 \le \sum_{j,a}|(L_j)_{a,z}|^2 = \langle z|\bigl(\mathcal{T}_+^*(I)+\mathcal{T}_-^*(I)\bigr)|z\rangle \le C.
\]
Conversely, given feasible $P,Q\succeq 0$, take Gram decompositions $P=\sum_i u_i u_i^\dagger$ and $Q=\sum_j v_j v_j^\dagger$ and form diagonal Kraus operators $\operatorname{diag}(u_i)$ (sign $+1$) and $\operatorname{diag}(v_j)$ (sign $-1$). These realize the exact off-diagonal Schur multiplier $\Kmat$ and have unsigned effect $\operatorname{diag}((P+Q)_{z,z})\preceq (\max_z (P+Q)_{z,z})I$. \qed
\end{proof}

\begin{theorem}[Optimal one-hot recovery]\label{thm:lpn-onehot}
Let $F=[d]^W$ ($d\ge 2$, $W\ge 1$) be the complete $d$-way one-hot domain, and set $\beta = r^{-2}-1$. For $0<r\le 1$, the minimum exact budget in Definition~\ref{def:lpn-recovery} is
\[
  C_\star = \Gamma_d^W - \beta_d^W,
  \qquad \Gamma_d = 1 + 2\left(1-\frac{1}{d}\right)\beta,
  \qquad \beta_d = \left(1-\frac{2}{d}\right)\beta.
\]
Moreover, there is an efficient signed phase instrument attaining $C_\star$ up to any prescribed gate precision.
\end{theorem}

\begin{proof}
Put $D=d^W$, $a=r^{-2}=1+\beta$, $L_0=1+(d-1)a$, and let $J_d\in\mathbb{R}^{d\times d}$ be the all-ones matrix. On a single block of size $d$, two distinct labels have Hamming distance $2$ and identical labels have distance $0$, so the inverse-noise matrix factors as
\[
  \Kmat = \bigl((1-a)I_d + a J_d\bigr)^{\otimes W}.
\]
The group $\mathbb{Z}_d^W$ of blockwise cyclic translations commutes with $\Kmat$ and preserves positivity and the objective in~\eqref{eq:sdp}. Averaging any feasible $(P,Q)$ over $\mathbb{Z}_d^W$ yields feasible $(\bar{P},\bar{Q})$ whose diagonal entries are constant, so $\bar{P}-\bar{Q}=\Kmat-tI$ for some $t\in\mathbb{R}$. Since $\bar{P},\bar{Q}\succeq 0$, we have $\Tr(\bar{P}+\bar{Q})\ge \|\bar{P}-\bar{Q}\|_1=\|\Kmat-tI\|_1$, whence $\max_z(\bar{P}+\bar{Q})_{z,z}=D^{-1}\Tr(\bar{P}+\bar{Q})\ge D^{-1}\|\Kmat-tI\|_1$. Conversely, the positive and negative spectral parts of $\Kmat-tI$ are translation-invariant and hence have constant diagonal, attaining $D^{-1}\|\Kmat-tI\|_1$.

Each factor $(1-a)I_d+aJ_d = -\beta I_d + a J_d$ has eigenvalue $L_0$ with multiplicity $1$ and $-\beta$ with multiplicity $d-1$. Thus the eigenvalues and multiplicities of $\Kmat$ are
\[
  \lambda_j = L_0^{W-j}(-\beta)^j,
  \qquad m_j = \binom{W}{j}(d-1)^j,
  \qquad 0\le j\le W.
\]
For $r=1$, $\beta=0$ gives $C_\star=1$, realized by the identity map and required by any off-diagonal entry. For $0<r<1$, since $L_0>1+\beta>\beta>0$, the eigenvalue of smallest magnitude is $\lambda_W=(-\beta)^W$. Summing signed multiplicities over $0\le j\le W$ gives
\[
  \sum_{j=0}^W m_j \sign(\lambda_j) = \sum_{j=0}^W \binom{W}{j}(d-1)^j(-1)^j = (2-d)^W.
\]
Since $|2-d|^W \le (d-1)^W = m_W$ for every $d\ge 2$, the mass $m_W$ at $\lambda_W$ absorbs the imbalance between positive and negative multiplicities; thus $t_*=\lambda_W$ is a weighted median of the spectrum and minimizes $t\mapsto \|\Kmat-tI\|_1$. Because $|\lambda_j|\ge |t_*|$ for all $j$, we have $|\lambda_j-t_*|=|\lambda_j|-t_*\sign(\lambda_j)$, giving
\[
  C_\star
  = \frac{1}{D}\sum_{j=0}^W m_j |\lambda_j - t_*|
  = \frac{\bigl(L_0+(d-1)\beta\bigr)^W - (-\beta)^W(2-d)^W}{d^W}
  = \Gamma_d^W - \beta_d^W.
\]

To implement the optimum efficiently, note that in the Fourier basis of $\mathbb{Z}_d^W$ (or $\F_2^{W\log_2 d}$ when $d$ is a power of two), every character with $j$ nonzero frequency blocks has eigenvalue $\lambda_j-t_*$ for $\Kmat-t_*I$, corresponding to the signed diagonal phase unitary with coefficient $(\lambda_j-t_*)/D$. Thus the instrument simply samples $j\in\{0,\ldots,W\}$ with probability $p_j = m_j|\lambda_j-t_*|/(DC_\star)$, samples a character with exactly $j$ nonzero frequency blocks uniformly within that class, applies its diagonal phase to $|z\rangle$, and outputs sign $\sign(\lambda_j-t_*)$. There are only $W+1$ class probabilities $p_j$, all computable to the required absolute precision in time polynomial in the public parameters and precision bits. \qed
\end{proof}

Restricting these diagonal phases to any efficiently specified subdomain of $[d]^W$ preserves the upper bound $C_\star$, while the optimality proof uses the full product $[d]^W$.

\subsection{Simultaneous Lower Bound Across Every Output Fiber}\label{subsec:all-fiber}

In the collapsing experiment, the adversary inspects the public matrix $M$ before choosing $y$. One might hope that a recovery tailored to the specific fiber $F_y=h_M^{-1}(y)$ could substantially beat $C_\star$. We now prove that for a uniform matrix $M$ with sufficient compression, this is impossible simultaneously for \emph{every} digest $y\in\F_2^n$. We break the proof into a dual error lemma, a simultaneous Walsh-balance lemma via Dhar and Dvir~\cite{dd}, and the final spectral witness.

\begin{lemma}[Dual lower bound for approximate recovery]\label{lem:lpn-dual}
Fix a fiber $F\subseteq [d]^W$ and let $\Kmat_F$ be the restriction of $\Kmat$ to $F$. For any universal single-shot recovery on $F$ of budget $C$ satisfying~\eqref{eq:lpn-error} with error $\zeta$, and for every zero-diagonal Hermitian matrix $Z\in\mathbb{C}^{F\times F}$ with $\|Z\|_\infty\le 1$,
\begin{equation}\label{eq:lpn-dual}
  C \ge \frac{1}{|F|}\Tr(\Kmat_F Z) - \zeta\|\Kmat_F \circ Z\|_\infty
    \ge \frac{1}{|F|}\Tr(\Kmat_F Z) - \zeta \Gamma_d^W.
\end{equation}
\end{lemma}

\begin{proof}
Let $P,Q\succeq 0$ be the Choi compressions of the positive and negative branches of $\mathcal{T}$ onto $\operatorname{span}\{|z,z\rangle : z\in F\}$ as in Proposition~\ref{prop:lpn-sdp}, so $\Tr(P+Q)\le |F|C$. Apply the error superoperator in~\eqref{eq:lpn-error} to the normalized maximally entangled state $|\Phi_F\rangle = |F|^{-1/2}\sum_{z\in F}|z\rangle_Z|z\rangle_R$, compress to the same Choi subspace (which is trace-norm contractive), and multiply by $|F|$. This produces a zero-diagonal matrix $V\in\mathbb{C}^{F\times F}$ with $\|V\|_1\le |F|\zeta$ and off-diagonal entries $V_{z,z'}=(P-Q)_{z,z'}/\Kmat_{z,z'}-1$, i.e., $(P-Q)_{z,z'}=\Kmat_{z,z'}+(\Kmat_F\circ V)_{z,z'}$ for $z\neq z'$. Since $Z$ has zero diagonal and $\|Z\|_\infty\le 1$,
\[
  |F|C \ge \Tr(P+Q) \ge \Tr\bigl((P-Q)Z\bigr) = \Tr(\Kmat_F Z) + \Tr\bigl(V(\Kmat_F\circ Z)\bigr).
\]
By trace duality, $|\Tr(V(\Kmat_F\circ Z))|\le \|V\|_1\|\Kmat_F\circ Z\|_\infty\le |F|\zeta\|\Kmat_F\circ Z\|_\infty$, giving the first inequality in~\eqref{eq:lpn-dual}. For the second, note that the unshifted character decomposition of $\Kmat$ on $[d]^W$ writes $\Kmat$ as a linear combination of rank-one diagonal-unitary conjugations with total absolute coefficient $G = D^{-1}\sum_{j=0}^W m_j|\lambda_j| = \Gamma_d^W$. Restricting to $F$ yields $\|\Kmat_F\circ Z\|_\infty \le G\|Z\|_\infty \le \Gamma_d^W$. \qed
\end{proof}

\begin{lemma}[Simultaneous low-frequency Walsh balance across all fibers]\label{lem:lpn-balance}
Let $M\leftarrow\F_2^{n\times m}$ be uniform, let $d\ge 2$ be a power of two, and fix the complete $d$-way one-hot encoding independently of $M$ ($m=Wd$, $k=W\log_2 d$, $D=d^W$, $\pi=2^{-n}$). Suppose $d,W\le\poly(n)$ and $h=k-n=\omega((\log n)^2)$. Set $L=\lceil\sqrt{h}\rceil$ and $R_L=\sum_{j=0}^L\binom{W}{j}(d-1)^j$. Identifying each block label with $\log_2 d$ bits, let $U_{z,\xi}=D^{-1/2}(-1)^{\langle z,\xi\rangle}$ be the Walsh matrix, and let $V_y\in\mathbb{R}^{F_y\times R_L}$ consist of the $R_L$ columns of $U$ with at most $L$ nonzero frequency blocks restricted to the rows $F_y=h_M^{-1}(y)$. For $\eta=\delta=2^{-h/128}$, eventually in $n$, with probability at least $1-\delta-2^{n-m}$ over $M$, simultaneously for every $y\in\F_2^n$,
\begin{equation}\label{eq:lpn-gram}
  \|\pi^{-1}V_y^\dagger V_y - I\|_\infty \le \eta
  \qquad\text{and}\qquad
  (1-\eta)\pi D \le |F_y| \le (1+\eta)\pi D.
\end{equation}
\end{lemma}

\begin{proof}
Since $W\ge k/\log_2 d > h/O(\log n)$, we have $L=\lceil\sqrt{h}\rceil\le W$ eventually. For any distinct retained frequencies $\xi,\xi'$, write $v=\xi+\xi'\neq 0$ and define the two fixed half-sets of encoded inputs
\[
  \mathcal{X}_v^\pm = \bigl\{E(z) : (-1)^{\langle v,z\rangle}=\pm 1\bigr\} \subseteq \F_2^m,
  \qquad |\mathcal{X}_v^\pm| = \frac{D}{2}.
\]
The $(\xi,\xi')$-entry of $\pi^{-1}V_y^\dagger V_y$ is $(\pi D)^{-1}\bigl(|\mathcal{X}_v^+\cap M^{-1}(y)| - |\mathcal{X}_v^-\cap M^{-1}(y)|\bigr)$, while the diagonal entries all equal $|F_y|/(\pi D)$, determined by the full encoded set $\mathcal{X}_{\rm all}=E([d]^W)$ of size $D$.

Set $\vartheta = \eta/R_L$, $\delta_0 = \delta/(2R_L^2+1)$, and $B = \max\{m(1+\vartheta)/(\vartheta\delta_0)^2,\,m\}$. Because $\log_2 R_L = O(\sqrt{h}\log n) = o(h)$, we obtain $\log_2(1/\vartheta)=h/128+o(h)$, $\log_2(1/\delta_0)=h/128+o(h)$, and therefore $\log_2 B = \frac{3}{128}h + o(h) < \frac{1}{32}h + o(h)$ (indeed $h\ge 8\log_2 B + 40$ eventually). In particular, $|\mathcal{X}_v^\pm|=D/2=2^{n+h-1} > 2^{20}B^4$, $m\ge 5\lceil\log_2 B\rceil+25$, and $t\coloneqq \lfloor\log_2|\mathcal{X}_v^\pm|-4\log_2 B-20\rfloor \ge n$.

By the binary linear-hashing theorem of Dhar and Dvir~\cite[Theorem~2.2]{dd}, for each fixed $\mathcal{X}\in\{\mathcal{X}_{\rm all}\}\cup\{\mathcal{X}_v^\pm\}$, a uniform surjective linear map $\F_2^m\to\F_2^t$ balances $\mathcal{X}$ across \emph{all} outputs in $\F_2^t$ to relative error at most $\vartheta$, except with probability at most $\delta_0$. Truncating to the first $n$ coordinates sums $2^{t-n}$ balanced fibers and hence preserves relative error at most $\vartheta$ across all $y\in\F_2^n$; moreover, every rank-$n$ matrix $M\in\F_2^{n\times m}$ has the same number of surjective extensions to $t$ rows, so the truncated matrix is a uniform rank-$n$ matrix. Taking a union bound over at most $2R_L^2+1$ sets on uniform rank-$n$ matrices, and noting that an unrestricted uniform $M\in\F_2^{n\times m}$ fails to have full row rank with probability less than $2^{n-m}$, we conclude that outside failure probability $\delta+2^{n-m}$, every entry of $\pi^{-1}V_y^\dagger V_y - I$ has magnitude at most $\vartheta$ for every $y\in\F_2^n$. The $\ell_\infty$ row-sum bound $\|\pi^{-1}V_y^\dagger V_y - I\|_\infty \le R_L\vartheta = \eta$ and the diagonal estimate $|F_y|/(\pi D)\in[1-\eta,1+\eta]$ follow immediately. \qed
\end{proof}

\begin{theorem}[Simultaneous lower bound for universal recovery]\label{thm:lpn-fibers}
Under the hypotheses of Lemma~\ref{lem:lpn-balance}, assume further that $0<\tau\le\tau_{\max}<1/2$ and $\tau W=O(\log n)$. With probability $1-2^{-\Omega(h)}$ over a uniform $M\in\F_2^{n\times m}$, simultaneously for every digest $y\in\F_2^n$ and every universal single-shot recovery on $F_y=h_M^{-1}(y)$ satisfying~\eqref{eq:lpn-error} with error $\zeta$,
\[
  C_y \ge \bigl(1-\zeta-\negl(n)\bigr)\,\Gamma_d^W.
\]
In particular, at exact or negligible target error $\zeta=\negl(n)$, the fiberwise minimum agrees with $C_\star$ up to a negligible relative error simultaneously on every fiber.
\end{theorem}

\begin{proof}
Condition on the good event of Lemma~\ref{lem:lpn-balance} (which fails with probability at most $\delta+2^{n-m}=2^{-\Omega(h)}$) and fix any $y\in\F_2^n$. Let $G=\Gamma_d^W$. In the Walsh basis, $\Kmat$ has the same eigenvalues $\lambda_j$ and multiplicities $m_j$ as in Theorem~\ref{thm:lpn-onehot}. Let $\Lambda_L$ be the diagonal matrix of eigenvalues for the $R_L$ retained frequencies (at most $L=\lceil\sqrt{h}\rceil$ nonzero blocks), and set $J_L=\sign(\Lambda_L)$. Define
\[
  O_y = \pi^{-1}V_y J_L V_y^\dagger,
  \qquad \alpha = \frac{\Tr(J_L)}{\pi D},
  \qquad Z_y = \frac{O_y - \alpha I}{1+\eta+|\alpha|}.
\]
Because every entry of $V_y$ has squared modulus $1/D$, every diagonal entry of $O_y$ equals $\alpha$, so $Z_y$ is Hermitian with zero diagonal. By~\eqref{eq:lpn-gram}, $\|O_y\|_\infty = \pi^{-1}\|V_y^\dagger V_y\|_\infty \le 1+\eta$, so $\|Z_y\|_\infty\le 1$, and $|\alpha|\le R_L/(\pi D) = R_L 2^{-h}$.

Split $\Kmat = \Kmat_{\rm low} + \Kmat_{\rm tail}$, where $\Kmat_{\rm low}$ is supported on the retained frequencies and $\Kmat_{\rm tail}$ on frequencies with $>L$ nonzero blocks. The normalized absolute spectral weights $m_j|\lambda_j|/(DG)$ form a $\mathrm{Bin}(W,v)$ distribution with parameter $v=(d-1)\beta/(L_0+(d-1)\beta) \le 1-r^2 \le 4\tau$. Let $\delta_L$ be its upper tail above $L$. Writing $V_y^\dagger V_y = \pi(I+H_y)$ with $\|H_y\|_\infty\le\eta$, the low-frequency pairing satisfies
\begin{align*}
  \Tr(\Kmat_{{\rm low},F_y} O_y)
  &= \pi \Tr\!\bigl(\Lambda_L (I+H_y) J_L (I+H_y)\bigr) \\
  &\ge \pi\bigl(1-2\eta-\eta^2\bigr)\Tr|\Lambda_L|
   = \pi(1-2\eta-\eta^2)DG(1-\delta_L),
\end{align*}
since $\Tr(\Lambda_L J_L)=\Tr|\Lambda_L|=DG(1-\delta_L)$ and the linear and quadratic error terms in $H_y$ have trace bounded in magnitude by $(2\eta+\eta^2)\Tr|\Lambda_L|$. For the tail, the positive operator $|\Kmat_{\rm tail}|$ on $[d]^W$ is translation-invariant with constant diagonal $\delta_L G$, so its restriction to $F_y$ has trace $|F_y|\delta_L G$, whence $\|\Kmat_{{\rm tail},F_y}\|_1 \le |F_y|\delta_L G$ and $|\Tr(\Kmat_{{\rm tail},F_y}O_y)| \le (1+\eta)|F_y|\delta_L G$.

Using $\Tr(\Kmat_{F_y})=|F_y|$ and $|F_y|\le(1+\eta)\pi D$ from~\eqref{eq:lpn-gram}, substituting into $Z_y$ gives
\[
  \frac{\Tr(\Kmat_{F_y} Z_y)}{|F_y|}
  \ge \frac{\Bigl[\frac{1-2\eta-\eta^2}{1+\eta}(1-\delta_L) - (1+\eta)\delta_L\Bigr]G - |\alpha|}{1+\eta+|\alpha|}.
\]
Since $G\ge 1$, for $\eta\le 1/8$ elementary algebra simplifies the right-hand side to at least $(1-5\eta-3\delta_L-2R_L 2^{-h})G$. Because $Wv\le 4\tau W = O(\log n)$ while $L=\lceil\sqrt{h}\rceil=\omega(\log n)$, the Chernoff tail bound $\delta_L\le (eWv/(L+1))^{L+1}$ is negligible in $n$, as are $\eta=2^{-h/128}$ and $R_L 2^{-h}$. Applying Lemma~\ref{lem:lpn-dual} yields $C_y\ge (1-\zeta-\negl(n))\Gamma_d^W$ simultaneously for all $y$. Finally, restricting the full-domain instrument of Theorem~\ref{thm:lpn-onehot} gives the upper bound $C_\star=\Gamma_d^W-\beta_d^W$; since $\beta_d/\Gamma_d<1/2$ and $W=\omega(\log n)$, we have $C_\star=(1-\negl(n))\Gamma_d^W$. \qed
\end{proof}

\begin{corollary}[Matched compressing instance for both bounds]\label{cor:lpn-matched}
Fix any compression ratio $\mathsf{R}>1$. Set $\lambda=n$, $d=2^{\lceil\log_2 n\rceil}$, $W=\lceil \mathsf{R}n/\log_2 d\rceil$, and $\tau=(\ln n)^2/n$. The unmodified one-hot hash $h_M$ maps $\mathsf{R}n+O(\log n)$ bits to $n$ bits with an explicit key of $nm=\Theta(n^3/\log n)$ bits. Under quantum decisional LPN at these parameters with $m=Wd$ samples, $h_M$ is standard collapsing with direct reduction loss $C_\star=n^{8\mathsf{R}\ln 2+o(1)}$. Independently of LPN hardness, Theorem~\ref{thm:lpn-fibers} applies to the exact same function.
\end{corollary}

\begin{proof}
Here $h=(\mathsf{R}-1)n+O(\log n)=\omega((\log n)^2)$, $\tau W=(\mathsf{R}\ln 2+o(1))\ln n$, and $W\tau^2=o(1)$. Since $\ln\Gamma_d = 8(1-1/d)\tau + O(\tau^2)$, we have $W\ln\Gamma_d = (8\mathsf{R}\ln 2+o(1))\ln n$, giving $C_\star=n^{8\mathsf{R}\ln 2+o(1)}$. Applying Theorem~\ref{thm:lpn-refinement} with the instrument of Theorem~\ref{thm:lpn-onehot} establishes the upper bound, while all hypotheses of Theorem~\ref{thm:lpn-fibers} are satisfied. \qed
\end{proof}

\section{Tighter Reductions from Dense--Sparse LPN}\label{sec:lpn-ds}

Theorem~\ref{thm:lpn-fibers} shows that for uniform keys, improving the single-shot recovery budget on individual fibers is information-theoretically blocked. We now show that moving to a dense public matrix with a hidden sparse factor---the dense--sparse LPN (DS-LPN) framework of Dao and Jain~\cite{dj}---allows our exact same phase-averaging engine to achieve \emph{constant} and even \emph{$1+o(1)$} advantage loss.

\begin{definition}[Distribution-specific DS-LPN]\label{def:lpn-ds}
Fix an efficiently samplable distribution $\mathcal{S}_N$ over matrices $S\in\F_2^{N\times m}$ whose columns each have Hamming weight at most $k_0$. Draw $S\leftarrow\mathcal{S}_N$ and an independent uniform $T\leftarrow\F_2^{n\times N}$, and set $A=TS$. The classical DS-LPN challenge compares $(A,A^\top s+e)$ against $(A,u)$, with $s,e,u$ as in Section~\ref{sec:lpn-reduction}. The target hash family uses public key $B=HS\in\F_2^{p\times m}$ with $p\le n$, where $H\leftarrow\F_2^{p\times N}$ is uniform and independent of $S$, and $S$ is drawn from the \emph{same} law $\mathcal{S}_N$. Only $B$ is revealed as the public key.
\end{definition}

\begin{theorem}[Direct reduction for the unmodified DS hash]\label{thm:lpn-ds}
For $h_B(z)=BE(z)$ and any efficient injective public encoding $E:\mathcal{Z}\to\F_2^m$ of weight at most $W$, every collapsing adversary $\mathcal{A}$ yields a quantum distinguisher $\mathcal{B}$ for Definition~\ref{def:lpn-ds} such that
\begin{equation}\label{eq:lpn-ds}
  \epsilon \le C\cdot \Adv_{\rm DS\text{-}LPN}(\mathcal{B}) + \delta_H + 2C\varepsilon_{\rm gate},
  \qquad
  \delta_H = \min\left\{1,\; 2^{-p}\sum_{j=1}^{\min(2k_0 W, N)}\binom{N}{j}\right\}.
\end{equation}
One may take $C=C_g$ for any bounded-weight encoding, and $C=C_\star$ on the complete one-hot domain. When $k>p$ and the right-hand side is negligible at the distinguisher's running time, the unmodified compressing hash $h_B$ is standard collapsing.
\end{theorem}

\begin{proof}
Given a DS-LPN challenge $(A,b)$ with $A=TS$, the reduction outputs the first $p$ rows of $A$ as the hash key $\pk=B$. Writing $H$ for the first $p$ rows of $T$, we have $B=HS$ with $H$ uniform and independent of $S\leftarrow\mathcal{S}_N$, reproducing the exact target key distribution without knowing $T$ or $S$.

For any pair of legal inputs $z,z'\in\mathcal{Z}$, the vector $v=E(z)+E(z')$ has weight at most $2W$; since each column of $S$ has weight at most $k_0$, the vector $Sv\in\F_2^N$ has weight at most $L_H=\min(2k_0 W,N)$. Every fixed nonzero vector in $\F_2^N$ lies in $\ker H$ with probability $2^{-p}$, so a union bound over all nonzero vectors of weight at most $L_H$ shows that with probability at least $1-\delta_H$ over $H$ (for every fixed $S$), no such vector lies in $\ker H$. On this compatible event, $B(E(z)+E(z'))=HSv=0$ implies $Sv=0$, which in turn implies $f(z)+f(z')=TSv=0$. Thus $|q_0-q_f|\le\delta_H$, and Theorem~\ref{thm:lpn-refinement} with Lemma~\ref{lem:lpn-inverse} (or Theorem~\ref{thm:lpn-onehot}) yields~\eqref{eq:lpn-ds}. Crucially, $\delta_H$ enters additively outside $C$. \qed
\end{proof}

\begin{corollary}[Constant and near-lossless noise regimes]\label{cor:lpn-ds-parameters}
Fix a constant column weight $k_0$, $c>1$, and constants $0<\omega,\rho<1$. Set
\[
\begin{gathered}
  n=\lfloor N/2\rfloor,\quad m=\Theta(N^c),\quad W=\lceil N^\omega\rceil,\quad
  d=2^{\lfloor\log_2(m/W)\rfloor},\\
  k=W\log_2 d,\quad p=\lfloor\rho k\rfloor,\qquad
  \Delta_{\rm ds} = \rho(c-\omega)-2k_0(1-\omega) > 0.
\end{gathered}
\]
Then $p\le n$ eventually, the public key has $pm=\Theta(N^{c+\omega}\log N)$ bits, and $\delta_H\le 2^{-(\Delta_{\rm ds}+o(1))W\log_2 N}$. The general recovery budget satisfies
\[
\begin{aligned}
  \tau = \frac{1}{8W} &\quad\Longrightarrow\quad C_g = e\bigl(1+o(1)\bigr),\\
  \tau = \frac{N^{-\chi}}{8W}\ \ (\chi>0) &\quad\Longrightarrow\quad C_g = 1 + N^{-\chi} + o(N^{-\chi}).
\end{aligned}
\]
\end{corollary}

\begin{proof}
Use $Wd\le m$ coordinates for the complete one-hot encoding and pad the remaining coordinates with zeros. Since $\omega<1$, we have $p=O(N^\omega\log N)=o(N)$, so $p\le n$ eventually, and $k=(c-\omega+o(1))W\log_2 N$. With $L_H=\min(2k_0 W,N)=2k_0 W$ eventually, the binomial-volume bound gives
\[
  \log_2\sum_{j=1}^{L_H}\binom{N}{j}
  \le L_H\log_2\left(\frac{eN}{L_H}\right)+O(\log N)
  = \bigl(2k_0(1-\omega)+o(1)\bigr)W\log_2 N.
\]
Subtracting $p=\lfloor\rho k\rfloor$ gives $\delta_H\le 2^{-(\Delta_{\rm ds}+o(1))W\log_2 N}$. Since $\ln g = 8\tau+O(\tau^2)$ as $\tau\to 0$, we obtain $W\ln g = 1+O(W^{-1})$ at $\tau=1/(8W)$ and $W\ln g = N^{-\chi}+O(N^{-2\chi}/W)$ at $\tau=N^{-\chi}/(8W)$; exponentiating yields both loss factors. \qed
\end{proof}

As a concrete instantiation, taking $(k_0,c,\omega,\rho)=(6,7/5,99/100,1/2)$ yields positive margin $\Delta_{\rm ds}=17/200$ and public key size $\Theta(N^{239/100}\log N)$ bits. As noted in Section~\ref{subsec:related}, the two noise rates correspond to distinct decisional assumptions; at the lower noise rate $n\tau=\Theta(N^{1-\omega-\chi})$, keeping the expected number of errors on $n$ equations growing polynomially requires $\chi<1-\omega$.

\section{Public LDPC Keys: Barriers, Restricted Extractors, and Single-Digest Characterization}\label{sec:ldpc}

In Section~\ref{sec:lpn-ds}, the sparse factor $S$ was hidden inside a dense public matrix $B=HS$. We now turn to the contrasting regime where the public matrix $M\in\F_2^{n\times m}$ is \emph{itself} a sparse low-density parity-check (LDPC) matrix with bounded row and column weights (as in constant-locality hashing~\cite{ahikv}). For any injective $E=\Expand$ of weight at most $W$ and any fixed key $M$, a collision $z\neq z'$ immediately yields a \emph{short kernel vector}
\[
  v = E(z)+E(z') \neq 0, \qquad Mv = 0, \qquad \wt(v)\le 2W.
\]
Thus, quantum hardness of finding a nonzero kernel vector of weight at most $2W$ on the key distribution implies quantum collision resistance with zero loss~\cite[Construction~4.1 and Lemma~4.2]{ahikv}. Standard collapsing, however, only provides a decision circuit acting on a single opening register and its entangled side register. We show why the LPN proof paradigm breaks down here, analyze key-distribution subtleties, give two restricted extractors, and then develop a general single-digest characterization and state-repair column-completion framework that isolates the remaining open structural step.

\subsection{Two Structural Barriers}\label{subsec:ldpc-barriers}

The first barrier shows that one cannot simply reuse the phase-averaging LPN reduction of Section~\ref{sec:lpn-reduction} at constant compression rate.

\begin{proposition}[Compression barrier for same-matrix LPN instantiation]\label{prop:ldpc-lpn-barrier}
Assume a constant aspect ratio $n/m=\alpha\in(0,1)$, compression $k>n$, and an injection $E:\mathcal{Z}\to\F_2^m$ of weight at most $W$. Let $\beta_0=H_2^{-1}(\alpha)\in(0,1/2]$ where $H_2$ is binary entropy. Then $W\ge\beta_0 m$. Moreover, for the same-matrix LPN challenge $(M,M^\top s+e)$ versus $(M,u)$ at noise rate $\tau\in(0,1/2)$ ($r=1-2\tau$), Gaussian elimination yields a classical polynomial-time distinguisher with advantage
\[
  \Adv_{\rm parity} \ge \frac{1}{2}r^m \ge \frac{1}{2}C_g^{-1/(2\beta_0)},
\]
and analogously $\Adv_{\rm parity}\ge \frac{1}{2}(2C_\star)^{-1/(2\beta_0)}$ for the optimal one-hot budget. In particular, any polynomial recovery budget at constant rate renders the corresponding same-matrix decisional LPN challenge broken with inverse-polynomial advantage.
\end{proposition}

\begin{proof}
If $W\le m/2$, volume counting gives $2^n < 2^k \le \sum_{j=0}^W\binom{m}{j}\le 2^{mH_2(W/m)}$, whence $H_2(W/m)>\alpha$ and $W\ge\beta_0 m$ (which also holds trivially if $W>m/2$). Since $n<m$, Gaussian elimination on $M$ finds a nonzero vector $v\in\ker M$ in polynomial time. Accepting when $\langle b,v\rangle=0$ yields acceptance probability $\frac{1}{2}(1+r^{\wt(v)})$ on $b=M^\top s+e$ and $\frac{1}{2}$ on uniform $b$, giving advantage $\frac{1}{2}r^{\wt(v)}\ge\frac{1}{2}r^m$. Because $C_g=(2r^{-2}-1)^W\ge r^{-2W}$ (and similarly $2C_\star\ge r^{-2W}$ for $d\ge 2$), we obtain $r^m\ge C_g^{-m/(2W)}\ge C_g^{-1/(2\beta_0)}$. Note that $v$ need not satisfy $\wt(v)\le 2W$; the obstruction is specific to the decisional LPN challenge used by the phase-averaging proof. \qed
\end{proof}

The second barrier highlights that even for the search assumption itself, the exact LDPC key distribution is delicate: unconditioned uniform regular matrices exhibit inverse-polynomial weak-key collisions.

\begin{proposition}[Weak-key collisions in unconditioned regular ensembles]\label{prop:ldpc-weak-key}
Sample $M\in\F_2^{n\times m}$ uniformly from all binary matrices of constant column weight $c\ge 1$ and constant row weight $b\ge 2$, assuming the ensemble is nonempty and $m>b(c+2)$. For any two fixed columns (say columns $1$ and $2$),
\[
  \Pr\bigl[M_{\cdot,1}=M_{\cdot,2}\bigr] \ge \bigl[(2c+1)(n^2m^2)^{2c}\bigr]^{-1}.
\]
Consequently, when columns $1$ and $2$ belong to the same one-hot block, an explicit QPT adversary breaks standard collapsing with inverse-polynomial advantage at least $\frac{1}{2}\Pr[M_{\cdot,1}=M_{\cdot,2}]$.
\end{proposition}

\begin{proof}
We define a deterministic map from any key $M$ in the ensemble to a terminal key with $M_{\cdot,1}=M_{\cdot,2}$ using at most $2c$ degree-preserving checkerboard switches, and bound the number of preimages. While $M_{\cdot,1}\neq M_{\cdot,2}$, pick the lexicographically first pair of rows $(i,j)$ where columns $(1,2)$ exhibit the pattern $(1,0)$ and $(0,1)$.
\begin{itemize}
  \item \emph{Case 1:} Some other column $u$ has $(M_{i,u},M_{j,u})=(1,0)$. Performing a checkerboard switch on rows $(i,j)$ and columns $(2,u)$ preserves all row and column weights and reduces the Hamming distance between columns $1$ and $2$ by $2$.
  \item \emph{Case 2:} No such column $u$ exists, so rows $i$ and $j$ share all their other $b-1$ incident columns. Pick the first such common column $u$. The number of columns incident to $i$, to $j$, or to any row neighbor of $u$ is at most $b + c(b-1) + b \le b(c+2) < m$, so we can pick the first column $v$ outside this excluded set and its first incident row $t$. First switch rows $(j,t)$ on columns $(u,v)$ (giving $(M_{i,u},M_{j,u})=(1,0)$ without touching columns $1,2$), then switch rows $(i,j)$ on columns $(2,u)$. Both switches preserve all degrees and reduce the mismatch by $2$.
\end{itemize}
Since column $1$ has weight $c$, at most $c$ rounds (hence at most $2c$ switches) reach a key with $M_{\cdot,1}=M_{\cdot,2}$. Each switch is specified by two rows and two columns (at most $n^2m^2$ choices), so from any terminal key there are at most $\sum_{\ell=0}^{2c}(n^2m^2)^\ell \le (2c+1)(n^2m^2)^{2c}$ possible reverse paths. This proves the probability lower bound. Whenever $M_{\cdot,1}=M_{\cdot,2}$ in the same block, fixing all other blocks yields two explicit colliding openings $z^{(1)},z^{(2)}$; preparing $(|z^{(1)}\rangle+|z^{(2)}\rangle)/\sqrt{2}$ and projecting onto it achieves advantage $1/2$ on this detectable event. \qed
\end{proof}

\subsection{Restricted Extractors for Structured Decision Circuits}\label{subsec:ldpc-extractors}

Throughout the remainder of this section, let $\rho_{M,y}$ be the subnormalized verified state (including side register $R$), $F_y=h_M^{-1}(y)$, $Q=Q_{M,y}$ the acceptance effect, and $X=X_{M,y}=\rho_{M,y}-\Delta_Z(\rho_{M,y})$, so $\epsilon=|\E_M\sum_y\Tr(QX)|$. All extractors receive keys from the same distribution as the adversary.

\begin{proposition}[Permutation extraction on the actual state]\label{prop:ldpc-permutation}
Suppose $M,y$ and the known attack circuit specify an operator $B=D_0+\sum_j\alpha_j V_j$, where $D_0$ is block diagonal in $Z$, each $V_j$ acts as $V_j|z,\phi\rangle=|\pi_j(z)\rangle V_{j,z}|\phi\rangle$ for a bijection $\pi_j$ on $\mathcal{Z}$ and unitary $V_{j,z}$ on $R$, $\sum_j|\alpha_j|\le\Lambda$ ($\Lambda>0$), and $\E_M\sum_y|\Tr[(2Q-I-B)X]|\le 2\kappa$. If $j$ can be sampled with probability $|\alpha_j|/\Lambda$ (to total-variation error $\nu$) and $\pi_j,\pi_j^{-1}$ are efficiently computable, an efficient extractor finds a collision with probability at least $2(\epsilon-\kappa)_+/\Lambda - \nu$.
\end{proposition}

\begin{proof}
Run $\mathcal{A}_0(M)$ and verify $\Pi_{M,y}$, measure $Z$ to obtain $z$, sample $j$ with probability $|\alpha_j|/\Lambda$ (failing on unused mass), and output $\{z,\pi_j(z)\}$ or $\{z,\pi_j^{-1}(z)\}$ with equal probability if the two inputs are distinct and share the same digest. On a fixed branch $(M,y)$, write $p_z=\Tr(\rho_{zz})$ and $T_\pi=\{z\in F_y : \pi(z)\in F_y,\ \pi(z)\neq z\}$. Positivity of $\rho$ yields $\|\rho_{zz'}\|_1\le\sqrt{p_z p_{z'}}$ (by Cauchy--Schwarz on a purification), so
\[
  |\Tr(V_j X)|
  \le \sum_{z\in T_{\pi_j}} \sqrt{p_z p_{\pi_j(z)}}
  \le \frac{1}{2}\left(\sum_{z\in T_{\pi_j}} p_z + \sum_{z\in \pi_j(T_{\pi_j})} p_z\right).
\]
The right-hand side is exactly the collision probability on branch $j$. Multiplying by $|\alpha_j|/\Lambda$, summing over $j$, and using $\Tr(X)=\Tr(D_0 X)=0$ gives $2\epsilon \le \Lambda p_{\rm col} + 2\kappa$, and sampling error $\nu$ subtracts at most $\nu$. \qed
\end{proof}

For our second restricted extractor, suppose $E(z)=(e_i(z_i))_i$ is a full product of constant-size block encodings. Tabulate $\mathcal{D}_i=\{e_i(a)+e_i(b) : a,b\}$ together with one realizing pair per entry, so $\mathcal{D}_E=\prod_i\mathcal{D}_i$ is the exact legal difference set. Let $R_E$ be block diagonal with row spaces $(\operatorname{span}\mathcal{D}_i)^\perp$ (for one-hot blocks, one even-parity check per block).

\begin{proposition}[Elimination of Clifford+$T,T^\dagger$ circuit displacements]\label{prop:ldpc-displacement}
Consider the complete coherent decision circuit $U$ in physical coordinates (including reversible decoding and all reference and work registers), given as an exact Clifford+$T,T^\dagger$ circuit on $q$ qubits. One can compute in polynomial time an affine cover $v_0+\im B$ of the observable's input displacements with $a=\operatorname{rank} B$ independent columns. Set $\widetilde{M}=\binom{M}{R_E}$ and $\ell=a-\operatorname{rank}(\widetilde{M}B)$. With cutoff $L$, an extractor runs in time $T_{\mathcal{A}_0}+\poly(|U|,q,m,n)+2^L\poly(m)$ and finds a collision with probability at least
\[
  (\epsilon-\eta_L)_+, \qquad
  \eta_L = \E_M\sum_{y:\,\ell(M,y)>L}\bigl|\Tr(Q_{M,y}X_{M,y})\bigr|.
\]
\end{proposition}

\begin{proof}
Propagate the output Pauli $Z_{\rm out}$ backwards through $U$ while tracking an affine subspace of binary Pauli labels. Each Clifford gate acts by a symplectic affine map; at a $T$ or $T^\dagger$ gate on qubit $j$, add the $Z_j$ direction to the basis whenever any covered label has an $X$ component on qubit $j$ (since $T^\dagger X T, T^\dagger Y T \in \operatorname{span}\{X,Y\}$ while $I,Z$ are fixed). Projecting the resulting polynomial-size cover onto the $X$-components of the physical input yields $v_0+\im B$, guaranteeing $x+x'\in v_0+\im B$ for every nonzero observable block between physical inputs $x$ and $x'$.

Solve $\widetilde{M}Bc = \widetilde{M}v_0$. If inconsistent, no legal colliding pair can be connected by the observable, so the branch signal is $0$. Otherwise, if $\ell\le L$, enumerate all $2^\ell$ solutions $c$ and check whether $v=v_0+Bc$ satisfies $v\neq 0$, $Mv=0$, and $v\in\mathcal{D}_E$; any passing $v$ yields a collision by blockwise lookup. If exhaustive search finds none, every off-diagonal block between distinct legal openings of $y$ vanishes, so $\Tr(Q_{M,y}X_{M,y})=0$. On every branch with a witness, $|\Tr(Q_{M,y}X_{M,y})|\le\Tr(\rho_{M,y})$, so summing over all branches with $\ell\le L$ gives collision probability at least $(\epsilon-\eta_L)_+$. \qed
\end{proof}

\subsection{Single-Digest Normal Form and Quantum-Certificate Equivalence}\label{subsec:ldpc-digest}

Neither circuit restriction above is known to hold for arbitrary QPT adversaries. We now show that \emph{every} collapsing distinguisher on $h_M(z)=ME(z)$ (requiring only injectivity of $E$ and $\wt(E(z))\le W$) can be transformed unconditionally into a single-digest verifiable state generator whose security against joint classical-certificate production is equivalent to standard collapsing under short-kernel hardness.

\begin{lemma}[Off-diagonal block encoding and opening extraction]\label{lem:ldpc-block}
Fix a collapsing adversary $\mathcal{A}$ with advantage $\epsilon$. For each $(M,y)$, let $P_z=|z\rangle\langle z|\otimes I_R$, $\Pi_y=\Pi_{M,y}$, and compress the final decision effect at both endpoints by $\Pi_y$ to obtain $Q$. Define
\[
  \Delta(Q) = \sum_z P_z Q P_z, \qquad S = Q-\Delta(Q), \qquad A = \frac{S}{2}, \qquad D = A^\dagger A = \frac{S^2}{4}.
\]
Then $\epsilon = |\E_M\sum_y\Tr(S\rho_{M,y})|$, $A=\Pi_y A\Pi_y$, $P_z A P_z=0$ for all $z$, and there is an efficient unitary $U$ whose clean-ancilla block is $A$. Consequently, given any subnormalized state $\tau$ supported on $F_y$, measuring $z$, applying $U$, and checking clean ancillas outputs a short kernel vector $E(z)+E(z')$ ($z'\neq z$) with probability $p_{\rm ext}(\tau)=\Tr(D\Delta(\tau))$.
\end{lemma}

\begin{proof}
Since $\Delta$ is self-adjoint in the trace pairing, $\Tr(Q(\rho-\Delta(\rho)))=\Tr(S\rho)$. Both $Q$ and $\Delta(Q)$ are positive contractions, so $-I\preceq S\preceq I$, $S=\Pi_y S\Pi_y$, and $P_z S P_z=0$. To block-encode $Q$, run the reversible decision circuit, check its acceptance flag, and uncompute, applying $\Pi_y$ at both endpoints (recording projection failures in fresh ancillas). To block-encode $\Delta(Q)$, additionally XOR the incoming label $z$ into a clean register before the circuit and XOR the outgoing label into it afterwards, checking for zero. Coherently selecting these two circuits with equal amplitudes and a relative minus sign, then unpreparing the control qubit, yields a unitary $U$ whose all-zero ancilla block is $(Q-\Delta(Q))/2=A$. Measuring $z$ in $\tau$ and applying the zero block $A$ succeeds with mass $\Tr(A\Delta(\tau)A^\dagger)=\Tr(D\Delta(\tau))$, and the resulting label $z'$ satisfies $h_M(z')=y$ and $z'\neq z$ since $A=\Pi_y A\Pi_y$ and $P_z A P_z=0$. \qed
\end{proof}

\begin{theorem}[Single-digest generator and verifier]\label{thm:ldpc-generator}
Let $a=a(\lambda)$ be an efficiently computable inverse-polynomial lower bound on $\epsilon$, and set $\nu=2^{-\lambda}$ and $T_0=\lceil 32a^{-2}\ln(1/\nu)\rceil$. There exist QPT procedures $(G,V)$ operating on the original key $M$ such that:
\begin{enumerate}
  \item $G(M)$ runs $\mathcal{A}_0(M)$ once, announces success with overall probability $p_{\rm gen}\ge (a/2)(1/2-\nu)$, and on success outputs a digest $y$ and a state $\sigma$ supported on $F_y$.
  \item $V(M,y,\cdot)$ has acceptance effect $F=I-(I-D)^{T_0}$ satisfying $0\preceq F\preceq T_0 D$ and $F\preceq \Pi_y$.
  \item Conditioned on successful generation, the average rejection probability of $V$ on $\sigma$ is at most $\epsilon_0 = 2\nu/p_{\rm gen}$, whereas under short-kernel hardness, dephasing the input of $\sigma$ yields negligible average acceptance.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $P$ project onto clean ancillas of $U$ from Lemma~\ref{lem:ldpc-block}, and set $R=U^\dagger P U$, so $PRP=D$ on $\im P$. Starting from $P=1$, alternate measurements of $R,P,R,P,\ldots$ following Marriott and Watrous~\cite{mw}. On each two-dimensional invariant subspace corresponding to an eigenvalue $u\in(0,1/4]$ of $D$, the indicators that consecutive outcomes match are independent $\mathrm{Ber}(u)$ variables (for $u=0$ they alternate deterministically). After an even number $L$ of tests, the probability of ending at $P=1$ is $[1+(1-2u)^L]/2\ge 1/2$, and each fine-grained record ending at $P=1$ acts as a scalar on each starting eigenspace.

Because $\E_M\sum_y\Tr(|S|\rho_{M,y})\ge \epsilon\ge a$ and the total trace is at most $1$, the initial spectral mass in the band $|S|\ge a/2$ (i.e., $u\ge a^2/16$) is at least $a/2$. Choose even $L$ such that $\exp[-2L(a^2/64)^2]\le\nu$. The generator $G$ accepts a run if it ends at $P=1$ and the empirical frequency of equal consecutive outcomes is at least $3a^2/64$. By Hoeffding's inequality, retention probability is at least $1/2-\nu$ on $u\ge a^2/16$ and at most $\nu$ on $u\le a^2/32$. Thus $p_{\rm gen}\ge (a/2)(1/2-\nu)$, while the total retained mass in $u\le a^2/32$ is at most $\nu$ before normalization.

The verifier $V$ checks $\Pi_y$, starts at $P=1$, and accepts if at least one consecutive pair agrees within $T_0$ tests. Its effect is $F=I-(I-D)^{T_0}\preceq T_0 D$ on $\im\Pi_y$ and $0$ off $\im\Pi_y$. Rejection on $u\ge a^2/32$ is at most $(1-a^2/32)^{T_0}\le \nu$, so total unnormalized rejection mass is at most $2\nu$, giving conditional rejection $\epsilon_0\le 2\nu/p_{\rm gen}$. Finally, on the dephased state $\Delta(\sigma)$, $\Tr(F\Delta(\sigma))\le T_0\Tr(D\Delta(\sigma))=T_0 p_{\rm ext}(\sigma)$ by Lemma~\ref{lem:ldpc-block}, which is negligible under short-kernel hardness. \qed
\end{proof}

\begin{theorem}[Classical syndrome certificate and collapsing equivalence]\label{thm:ldpc-certificate}
Suppose a QPT procedure, given $M$, outputs classical $(y,w)$ and a candidate state $\tau_0$ such that with joint probability $\eta$, $\wt(w)\le W$, $Mw=y$, and $V(M,y,\tau_0)$ accepts (here $w$ need not lie in $\im E$). Then a QPT algorithm on the same key distribution finds a short kernel vector with probability at least $\eta/(T_0+1)$.

Conversely, under short-kernel hardness, standard collapsing of $h_M$ is equivalent to the non-existence of any QPT generator--verifier pair $(G,V)$ having non-negligible generation probability, near-perfect honest acceptance, and negligible joint probability of outputting a legal opening together with a passing state for the same digest.
\end{theorem}

\begin{proof}
Given $(y,w,\tau_0)$, check $\wt(w)\le W$ and $Mw=y$, then project $\tau_0$ onto $\Pi_y$ to obtain subnormalized state $\tau$. Set $J=P_{z_0}$ if $E(z_0)=w$ for a (unique) legal label $z_0$, and $J=0$ otherwise (the algorithm only needs to test $E(z)=w$ after measuring $z$). Measure $Z$ in $\tau$: if $E(z)\neq w$, output $E(z)+w$, which is a nonzero short kernel vector with mass $b=\Tr((I-J)\tau)$. Otherwise apply the zero block $A$ (Lemma~\ref{lem:ldpc-block}) and measure the new label $z'$, outputting $E(z')+w$ with mass $e=\Tr(DJ\tau J)$. The two events are disjoint. By the Hilbert--Schmidt triangle inequality and $F\preceq T_0 D$ (Theorem~\ref{thm:ldpc-generator}),
\[
  \sqrt{\Tr(F\tau)}
  \le \|\sqrt{F}J\sqrt{\tau}\|_2 + \|\sqrt{F}(I-J)\sqrt{\tau}\|_2
  \le \sqrt{T_0 e} + \sqrt{b}
  \le \sqrt{(T_0+1)(e+b)}.
\]
Squaring and averaging over all keys and branch weights yields short-kernel success probability at least $\eta/(T_0+1)$.

For the converse direction of the equivalence, if a generator--verifier pair $(G,V)$ has non-negligible generation mass $p_{\rm gen}$, honest acceptance $p_{\rm gen}-o(p_{\rm gen})$, and negligible joint probability of producing an opening and a passing state for the same digest, then submitting $G$'s output to the collapsing game (or a fixed legal input with forced rejection on generation failure) and running $V$ as $\mathcal{A}_1$ achieves non-negligible advantage: the measured game can be simulated by recording the measured opening before running $V$, which succeeds only with negligible probability. \qed
\end{proof}

\subsection{Local Statistics via State Repair and Column Completion}\label{subsec:ldpc-column}

Theorem~\ref{thm:ldpc-certificate} reduces breaking short-kernel hardness to producing, for an actually generated digest $y$, a classical weight-$\le W$ solution $w$ to $Mw=y$ while keeping the residual state accepted by $V$. We now show that a polynomial-size table of local statistics can always be extracted from a single generated state while preserving $V$-acceptance, and that logarithmic tail concentration in this table suffices to recover $w$ or a short kernel vector deterministically.

\begin{lemma}[Deterministic column-subset solver]\label{lem:ldpc-column-solver}
Given any public matrix $M\in\F_2^{n\times m}$, digest $y\in\F_2^n$, and column subset $C\subseteq\{1,\ldots,m\}$ with $|C|\le 4W$, there is a deterministic polynomial-time algorithm that either outputs a nonzero kernel vector of $M$ supported on $C$ of weight at most $2W$, outputs a solution $w$ supported on $C$ with $Mw=y$ and $\wt(w)\le W$, or certifies that no such $w$ exists.
\end{lemma}

\begin{proof}
Compute a basis for $K=\ker M_C$. If $|K|\le 2W+1$, solve $M_C w=y$ by Gaussian elimination and, if consistent, enumerate the at most $2W+1$ affine solutions to test $\wt(w)\le W$. If $|K|>2W+1$, select a subspace $K'\subseteq K$ of minimal dimension with size $N=|K'|>2W+1$ (so $N\le 2(2W+1)$) and enumerate $K'$. Because every active coordinate is $1$ on exactly $N/2$ words of $K'$, the sum of weights of all words in $K'$ is at most $|C|N/2\le 2WN$. If every nonzero word in $K'$ had weight at least $2W+1$, their total weight would be at least $(N-1)(2W+1)>2WN$, a contradiction. Extending the resulting short nonzero word by zeros outside $C$ yields a short kernel vector of $M$. \qed
\end{proof}

\begin{theorem}[Consistent local statistics via state repair]\label{thm:ldpc-stats}
Condition on a successful run of $G(M)$ from Theorem~\ref{thm:ldpc-generator}, returning $(y,\sigma)$ with average rejection probability at most $\epsilon_0$. Fix $s\le\poly(\lambda)$ efficiently computable Boolean predicates $f_1,\ldots,f_s:\mathcal{Z}\to\{0,1\}$ (which may depend on $M,y$) and inverse-polynomial tolerances $0<b,\kappa<1/4$. There is a QPT procedure operating on this single state $\sigma$ that returns an estimate table $(\widehat{\mu}_1,\ldots,\widehat{\mu}_s)$ and a residual state such that, except with probability $O(\kappa+\epsilon_0/\kappa)$, the procedure completes, there exists a single probability distribution $\pi$ on the legal fiber $F_y=h_M^{-1}(y)$ satisfying
\begin{equation}\label{eq:local-stats}
  \max_{1\le j\le s} \bigl|\widehat{\mu}_j - \E_{z\sim\pi}[f_j(z)]\bigr| \le b,
\end{equation}
and a subsequent run of $V$ accepts the residual state.
\end{theorem}

\begin{proof}
We combine an almost-projective estimator for $F$ with the state-repair lemma of Chiesa, Ma, Spooner, and Zhandry~\cite[Section~4.3, Lemma~4.10 and Claim~4.14]{cmsz} and an Azuma martingale argument.

\emph{Step 1: Almost-projective estimation of $F$.} Purify $V$ and mix with independent always-accept and always-reject branches so the clean-ancilla acceptance effect becomes $I/4+F/2$. On an $F$-eigenvector of eigenvalue $u\in[0,1]$, alternating clean-ancilla projections with conjugated acceptance projections yields independent equality indicators of mean $q=1/4+u/2\in[1/4,3/4]$. Running an even number $O(\xi^{-2}\log(1/\delta))$ of alternating tests and reporting $2\hat{q}-1/2$ clipped to $[0,1]$ estimates $u$ to precision $\xi/2$ with error at most $\delta/8$. If the ancillas are not clean at the end, repeat alternating pairs until restored; each pair succeeds with probability $2q(1-q)\ge 3/8$, so $O(\log(1/\delta))$ attempts fail with probability at most $\delta/8$. Because each successful fine record acts as a scalar on each $F$-eigenspace, consecutive estimates differ by at most $\xi$ except with probability $\delta$.

\emph{Step 2: Repeated queries with state repair.} We perform $R=\lceil 2s^2 b^{-2}\ln(2s/\kappa)\rceil$ rounds. In round $i$, first check legality $\Pi_y$ (halting on failure), then sample $J_i\leftarrow\{1,\ldots,s\}$ uniformly and independently of prior history, measure the bit $B_i=f_{J_i}(Z)$, and apply CMSZ state repair with budget $T$. Each query has $B=3$ outcomes (illegal, legal with $0$, legal with $1$). By~\cite[Lemma~4.10 and Claim~4.14]{cmsz}, the post-repair estimate $p'$ satisfies $\Pr[|p'-p|>2\xi]\le B(\delta+1/T)+4\sqrt{\delta}$. Setting
\[
  \xi = \frac{\kappa}{16(R+1)}, \qquad
  \delta = \left(\frac{\kappa}{100B(R+1)}\right)^2, \qquad
  T = \left\lceil\frac{100B(R+1)}{\kappa}\right\rceil,
\]
the total drift failure probability across all $R$ rounds is $O(\kappa)$. Since the initial average rejection probability is at most $\epsilon_0$, Markov's inequality bounds the initial $F$-mass below $1-\kappa/8$ by $8\epsilon_0/\kappa$; hence the initial estimate is at least $1-\kappa/4$ except with probability $O(\epsilon_0/\kappa+\delta)$. Absent drift failures, all estimates remain above $1-\kappa/2$. Because illegal states have $F$-eigenvalue $0$, an illegal outcome after a high estimate has joint probability $O(\delta)$ per round, and a final rejection after a high estimate has joint probability at most $\kappa/2+\xi+O(\delta)$.

\emph{Step 3: Martingale concentration.} Define $\widehat{\mu}_j = (s/R)\sum_{i=1}^R \mathbf{1}_{\{J_i=j\}}B_i$. In any surviving round $i$, let $\pi_i$ be the diagonal input distribution of the legal state immediately before sampling $J_i$ (the legality check commutes with reading $f_{J_i}$). Then
\[
  \E\bigl[s\mathbf{1}_{\{J_i=j\}}B_i \mid \text{history}\bigr] = \E_{z\sim\pi_i}[f_j(z)].
\]
The increments $s\mathbf{1}_{\{J_i=j\}}B_i - \E_{\pi_i}[f_j]$ (set to $0$ after any halt) form a martingale difference sequence bounded in magnitude by $s$. By Azuma's inequality and a union bound over $j\in\{1,\ldots,s\}$, the probability of completing with some entry violating~\eqref{eq:local-stats} for the mixture distribution $\pi = R^{-1}\sum_{i=1}^R \pi_i$ on $F_y$ is at most $\kappa$. Combining all failure events gives total bad probability $O(\kappa+\epsilon_0/\kappa)$. \qed
\end{proof}

\begin{corollary}[Conditional extraction from concentrated occupancy tables]\label{cor:ldpc-column}
For the complete $d$-way one-hot domain with constant $d>4$ ($m=dW$), run Theorem~\ref{thm:ldpc-stats} on the $m$ coordinate-occupancy predicates $f_j(z)=E(z)_j$ with precision $b\le 1/m$. Fix constants $0<\gamma<4$ and $c>0$ with $c\ln\lambda+1\le \gamma W/2$, and let $C$ consist of the $\lfloor(4-\gamma)W\rfloor$ columns with largest $\widehat{\mu}_j$. If, conditioned on successful generation, the probability of completing with
\begin{equation}\label{eq:tail-cond}
  \sum_{j\notin C}\widehat{\mu}_j \le c\ln\lambda
\end{equation}
is $\alpha$, then a QPT algorithm finds a short kernel vector of $M$ with probability at least
\[
  \frac{p_{\rm gen}}{T_0+1}\bigl(\alpha - O(\kappa+\epsilon_0/\kappa)\bigr)_+.
\]
\end{corollary}

\begin{proof}
Whenever the good event of Theorem~\ref{thm:ldpc-stats} and~\eqref{eq:tail-cond} both hold, the single legal distribution $\pi$ on $F_y$ satisfies $\E_{z\sim\pi}[\sum_{j\notin C}E(z)_j] \le c\ln\lambda + mb \le c\ln\lambda + 1 \eqqcolon t$. Hence some legal opening $z^*\in F_y$ uses at most $t$ columns outside $C$. Extending $C$ uniformly without replacement to $4W$ columns leaves at least $\gamma W$ free slots; since $t\le \gamma W/2$, the probability that a random completion $C'$ covers all missing columns of $z^*$ is at least $(\gamma/(2d))^t$, which is inverse-polynomial in $\lambda$. Repeating polynomially many independent completions reduces the miss probability below $\kappa$. On each completion $C'$, Lemma~\ref{lem:ldpc-column-solver} deterministically recovers either a short kernel vector directly or a valid weight-$\le W$ solution $w$ to $Mw=y$ whenever $z^*$ is covered. Passing $w$ and the residual state to Theorem~\ref{thm:ldpc-certificate} (counting direct short-kernel outputs at full weight) and subtracting the unconditional bad probability $O(\kappa+\epsilon_0/\kappa)$ before multiplying by $p_{\rm gen}$ proves the bound. \qed
\end{proof}

\begin{remark}[The remaining open structural problem]\label{prob:ldpc-open}
For a specified, efficiently sampled constant-locality public LDPC family at fixed compression ratio, does quantum hardness of short-kernel search at threshold $2W$ imply standard collapsing of $h_M(z)=M\Expand(z)$ against all QPT adversaries? By Theorem~\ref{thm:ldpc-certificate} and Corollary~\ref{cor:ldpc-column}, it would suffice either to extract a short kernel vector directly or to establish a non-negligible lower bound on the concentration frequency $\alpha$ in~\eqref{eq:tail-cond} (or an alternative decoder producing a weight-$\le W$ syndrome solution jointly with a $V$-accepted state). Bounded row and column degrees alone do not currently establish a lower bound on $\alpha$, a polynomial permutation budget in Proposition~\ref{prop:ldpc-permutation}, or a bound on the discarded advantage $\eta_L$ in Proposition~\ref{prop:ldpc-displacement}.
\end{remark}

\paragraph{Use of generative AI.}
The accompanying supplementary material describes the use of generative AI in the drafting of this paper and in the underlying research notes.

\end{document}